\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}
\newtheorem{question}[thm]{Question}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\usepackage{tikz}
\definecolor{sea}{RGB}{0,112,107}
\definecolor{rust}{RGB}{177,70,23}
\title{Identifying pair loss in a cold holmium gas}
\author{GPT 6.3 and Banica 2.2}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study how to distinguish pair loss from independent losses in a cold holmium gas. For fixed one-body and pair clocks the mean decay is a mixture of exponentials. We bound the pair contribution by comparing counts at a common delay after random removal of atoms. Using a theorem of Korec on sums of squares we find the first ambiguity of complementary microwave sweeps at spin 11, the upper hyperfine level of holmium. Resonant pulses recover all 78 pair weights. For inverse norm at most 27 we locate the shortest pulse interval to within $10^{-9}$. At the upper endpoint of this enclosure exactly 195 settings are needed. We locate the transition to 194 settings and prove that 78 suffice on a sufficiently long interval. These are proposed experiments.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}
A cloud of holmium atoms is loaded into an optical trap. The light used for
loading is switched off. When one counts the atoms left after a short time,
quite a few have disappeared. Did they leave in pairs?

This question arises from the measurements of Yip \cite[Table 3.2]{Yip}. There are
23 magnetic sublevels in the upper hyperfine level $F=11$ of $^{165}{\rm Ho}$.
An atom in one of these states might be considerably easier to lose than
an atom in another state. Even without a single collision, the average loss
rate per surviving atom could then decrease with time.

Suppose that, just before starting the clock, we can remove atoms
independently with probabilities depending on $i=|m_F|$. Write $x_i$ for
the probability of keeping an atom. The pair contribution to the initial
loss per original atom is a quadratic form in $x$.

\begin{introthm}
Let $Q(x)=\sum_{0\le i\le j\le F}W_{ij}x_ix_j$ and $x_i(z)=z^{F^2-i^2}$.
The curves $Q(x(z))$ and $Q({\bf1}-x(z))$, $0<z<1$, determine $W$ exactly for
integer spins $0\le F\le10$. At $F=11$ they have rank $77$ on $78$ weights.
Changing the retention of class $5$ alone gives the missing measurement.
\end{introthm}

The exponent in this statement comes from driving the transition
$F\leftrightarrow F-1$ with a linearly polarized microwave field. A sweep
through resonance gives the power of $z$. Leaving the frequency fixed and
varying the duration of the pulse gives a different answer to our problem.

\begin{introthm}
For $0\le i\le11$ put $w_i(s)=(1+\cos(s\sqrt{121-i^2}))/2$.
The values of $\sum_{i\le j}W_{ij}w_i(s)w_j(s)$ at $s=k/8$, $0\le k<133$,
determine all $78$ real coefficients. With $384$ points on the same grid,
least squares gives Euclidean error at most $27\varepsilon$ for a root
mean square error $\varepsilon$ in these values.
\end{introthm}

The maximum area of the 384 pulses is $383/8=47.875$. During a
long pulse the atoms may lose coherence. How short can we make the longest
pulse if we repeat some readings more often than others?

\begin{introthm}
Put $w_i(s)=(1+\cos(s\sqrt{121-i^2}))/2$ for $0\le i\le11$. Let $S_*$
be the least $S$ admitting a probability measure $\nu$ on $[0,S]$ with
\[
 \sum_{i\le j}W_{ij}^2\le27^2\int_0^S
       \left(\sum_{i\le j}W_{ij}w_i(s)w_j(s)\right)^2\,d\nu(s)
\]
for all real tables $W$. Then $37.123451432<S_*<37.123451433$.
At $S=37.123451433$ the minimum number of distinct areas is $195$.
At $S=37.123451455$ it is $194$. For all sufficiently large $S$ it
is $78$, even with equal weights.
\end{introthm}

The rank bound of 78 can thus be very far from the answer for short
pulses. To show that 195 areas are needed we force every design to
put mass in specified disjoint intervals. In one of these intervals
we can even force it to use 2 distinct points.

The distinction between the 2 microwave experiments has an arithmetic
explanation. In the first experiment
we have to add squares in pairs. In the second one we have to add square
roots. For instance $2^2+11^2=5^2+10^2$, whereas
$\sqrt{117}+0$ and $\sqrt{96}+\sqrt{21}$ are different. The second sweep resolves any single coincidence.
The surprise at $11$ is a dependence involving 7 such coincidences.

The general rank calculation brings us to the functions satisfying
\[
 f(i)+f(j)=f(k)+f(l)\qquad\hbox{if}\qquad i^2+j^2=k^2+l^2.
\]
Korec \cite{Korec} solved this problem in 1998, including the descent to
the 6 arguments $0,1,2,3,4,6$. His result gives exactly the part of the
rank calculation concerning dependencies among the measurements. We use
it to compute the ambiguity among the unknowns, give an integral basis
for it and solve the extra measurement problem for holmium. The two
spaces have quite different dimensions.

There is a prior question. How does one even measure $Q$? Turning up the
power of the trap changes many things at once. We propose to keep the trap
fixed and vary the fraction of atoms retained. If the expected initial
loss is a sum over atoms and pairs, the linear and quadratic parts separate
by taking 2 initial slopes. This works also when a collision expels just
one atom. Answering the question in the opening paragraph in the literal
sense would require information on the number of atoms lost per collision.

Even a comparison at a single positive time can help. Let $d_t(u)$
be the fraction lost by time $t$ after a uniform retention $u$, divided
by $t$, using ratios of mean counts. For fixed one-body and pair clocks
with initial pair contribution $B$ we have, at every delay,
\[
 -B/4\le d_t(1)-d_t(1/4)\le B .
\]
Thus a difference of either sign detects pairs. The sign itself can
reverse, as we show with 7 atoms. We give a time range where the
ordering is guaranteed and use a third retention to estimate $B$ more
precisely at short times.

Even if the class $5$ measurement can be made, the sweeps have a serious
limitation. We exhibit 2 tables differing by a unit at $(1,1)$ whose
sweep signals differ by less than $2\times10^{-14}$ throughout. This
is why we propose the resonant experiment. Both designs require calibrated
control of the gas. The existing measurements leave the origin of the loss open.

The paper is organized as follows. In Sections 1--3 we discuss the holmium
data, the ambiguity of a decay curve and the effect of removing atoms.
In Section 4 we obtain the retention probabilities from the microwave
coupling. In Sections 5--6 we compute the rank of the sweeps and solve
the problem at spin 11. In Sections 7--8 we study resonant pulses and
optimize their length and number. Section 9 deals with phase
measurements, including a way of distinguishing the signs of the
magnetic quantum numbers. We end with the experiment on holmium.

\medskip
\noindent\textit{Acknowledgments.} We thank Claude for the proof that 195
areas are necessary at $37.123451433$, the accompanying programs and
tables, the question about longer intervals, the test at an arbitrary delay,
and the example with many targets in Section 3.

\section{Trapped holmium}

A disappearance experiment begins with a choice of trap. For holmium
there are at least 3 relevant preparations, and it is useful to see just
how different their interpretation can be.

In a magnetic trap the orientation of the magnetic moment determines
whether the atom is trapped at all. In their work on dysprosium,
Newman et al.\ \cite{Newman} also report measurements on holmium. At
$690\pm50$ mK they infer a magnetic reorientation coefficient of
$(5\pm2)\,10^{-12}\ {\rm cm}^3/{\rm s}$. The hyperfine composition enters
the conversion of the observed loss to a collision rate.

In a magneto-optical trap there is resonant light as well. Miao, Hostetter,
Stratis and Saffman \cite{Miao} obtained lifetimes of $10$--$43$ ms.
They report a typical population of $1.5\times10^4$ atoms, and infer that
over $99\%$ of them occupy $F=11$. Their data showed no clear evidence of fast
two-body loss. Hemmerling et al.\ \cite{Hem} likewise found no evidence
requiring a two-body term in their analysis of the trap.

The experiment of interest here is the optical dipole trap of Yip
\cite[Chapter 3]{Yip}, operating at 532 nm. The remaining atoms were
observed after a variable holding time. The atoms were not optically
pumped into a single magnetic sublevel. We shall consider a mixture
within $F=11$. The purity reported for the magneto-optical trap above
must be checked again after transfer.

Here are the results in Yip \cite[Table 3.2 and Fig.~3.12]{Yip}.
At each trap power the exponential fit and the joint fit describe the
same decay data. The respective equations are
\[
 \dot N=-\gamma N,\qquad \dot N=-\alpha N-\beta N^2.
\]
We keep the signal convention of the experiment, with the 3 fitted
coefficients in $\mathrm{s}^{-1}$, and reproduce the quoted uncertainties.
\begin{center}
\renewcommand{\arraystretch}{1.455}
\setlength{\tabcolsep}{10pt}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Power & Depth $U/k_B$ & Exponential & Joint fit $\alpha$ & Joint fit $\beta$\\
\midrule
2 W & $450\ \mu{\rm K}$ & $19.8\pm2.4$ & $8.42\pm2.10$ & $55.7\pm7.4$\\
2.5 W & $560\ \mu{\rm K}$ & $19.5\pm1.3$ & $12.9\pm0.9$ & $32.0\pm3.1$\\
3 W & $670\ \mu{\rm K}$ & $21.1\pm1.2$ & $8.42\pm2.10$ & $27.2\pm4.2$\\
\bottomrule
\end{tabular}
\end{center}
The identical entries for $\alpha$ at 2 W and 3 W are as printed in the original table.
Yip \cite[pp.~48--49]{Yip} discusses collisions in which an atom drops
from $F=11$ to $F=10$. Contrary to expectation, the fitted quadratic
coefficient $\beta$ decreased as the trap power increased. Yip regarded
the results of the collision measurements as inconclusive.

\begin{center}
\begin{tikzpicture}[x=8.7cm,y=.0825cm,font=\small]
\foreach \y in {0,20,40,60}{
 \draw[black!14] (0,\y)--(1.05,\y);
 \node[left] at (0,\y) {\y};}
\foreach \x/\p in {0.06/2,0.53/2.5,1/3}{\node[below] at (\x,0) {\p\ W};}
\foreach \x/\y/\d in {.06/55.7/7.4,.53/32.0/3.1,1/27.2/4.2}{
\draw[rust,thick] (\x,{\y-\d})--(\x,{\y+\d});
\fill[rust] (\x,\y) circle[radius=2.2pt];}
\foreach \x/\y/\d in {.06/19.8/2.4,.53/19.5/1.3,1/21.1/1.2}{
\draw[sea,thick] (\x,{\y-\d})--(\x,{\y+\d});
\fill[sea] (\x,\y) circle[radius=2.2pt];}
\node[right,rust] at (1.055,32) {Quadratic coefficient};
\node[right,sea] at (1.055,15) {Exponential rate};
\node[left] at (0,69) {$\mathrm{s}^{-1}$};
\end{tikzpicture}
\end{center}
The two sets of points refer to different fits. In a separate series
Yip \cite[Figs.~3.10--3.11]{Yip} changed the chopping frequency during
loading and readout from 50 to 250 kHz, along with other improvements.
The dependence of lifetime on power became weaker.

Let $N_{\rm at}$ be atom number, $n=N_{\rm at}\rho$ the spatial density, $\int\rho=1$ and $N=cN_{\rm at}$ the signal. If the true local atom loss rate is $K_2n^2$, integrating gives
\[
 \beta_{\rm signal}=\frac{K_2}{cV_{\rm eff}},\qquad
 V_{\rm eff}=\left(\int \rho^2\right)^{-1}
 =8\pi^{3/2}\sigma_x\sigma_y\sigma_z
\]
for a Gaussian with rms widths $\sigma_i$. Normalizing separately by each initial count changes $c$ again. Mixtures involve several overlaps $\int\rho_i\rho_j$.

In a harmonic trap of fixed geometry with frequencies proportional to $\sqrt P$, a thermal cloud has $V_{\rm eff}\propto(T/P)^{3/2}$. Fixed $K_2$ and $c$ would reproduce the endpoint ratio with $T_3/T_2\simeq2.42$. This example illustrates the need for thermometry. Yip's $150\ \mu{\rm K}$ estimate concerns the MOT. The table alone gives neither the overlap nor a microscopic rate.

Here and below the term pair loss refers to loss caused by an event
involving 2 atoms. In particular we count 2 lost atoms when both
participants leave. The distinction between the event rate and the atom
loss rate matters even in a trap with very few atoms. See the experiments
of Fuhrmanek et al.\ \cite{Fuhr} and the fluctuation analysis of
Sortais et al.\ \cite{Sort} on rubidium.

\section{What a decay curve determines}

Consider first the fit involving $\alpha,\beta$. Normalize to
$S=N/N(0)$ and put $b=\beta N(0)$. For $\alpha,b>0$ the elementary
solution of the differential equation reads
\[
 S(t)=\frac{e^{-\alpha t}}{1+(b/\alpha)(1-e^{-\alpha t})}
     =(1-q)\sum_{j=1}^\infty q^{j-1}e^{-j\alpha t},
 \qquad q=\frac b{\alpha+b}.
\]
Thus we can obtain precisely the same curve by giving each atom a random
rate $j\alpha$ with the geometric law on the right, and letting all atoms
leave independently. For $\alpha=0$ the solution is $1/(1+bt)$, the
Laplace transform of an exponential distribution of mean $b$.

Now remove a random fraction of the atoms independently of their rates.
This changes the initial count but leaves the distribution of rates among
the retained atoms unchanged. Hence the same normalized decay is seen
at every retention in this independent model.

The freedom to distribute rates is important. A prescribed list of
23 distinct one-body rates cannot give the infinite series above exactly.
There are other possible sources of variation, such as the energy of an
atom in the trap. It is natural to ask how far this ambiguity extends if
we start from a finite stochastic system, with arbitrary pair rates.

\begin{defn}
A fixed cloud consists of a finite set $V$ of atoms, with loss clocks
indexed by $(e,D)$, where $\emptyset\ne D\subset e\subset V$, inclusions
allowing equality. At rate $r_{eD}\ge0$, the clock removes $D$ if all
atoms of $e$ are present. The clocks are independent Poisson processes.
Only removals are allowed.
\end{defn}

We can take $e=\{a\}$ for one-body loss. For $e=\{a,b\}$ we have
3 possible clocks, with $D=\{a\},\{b\},\{a,b\}$. A removal of $a$
disables every clock requiring $a$. Thus the remaining atoms need not
have independent lifetimes. Related annihilation processes on graphs
are studied by Penrose and Sudbury \cite{PS}.

\begin{thm}
Let $V_t$ be the surviving set of a fixed cloud, with $V_0=V$. For
each $A\subset V$ there is a probability measure $\nu_A$ such that
\[
 {\mathbb P}(A\subset V_t)=\int_0^\infty e^{-rt}\,d\nu_A(r)
\]
for all $t\ge0$. For a random initial cloud, with random fixed rates
and $0<E(\#V)<\infty$, the same conclusion holds for the normalized
mean count $E(\#V_t)/E(\#V)$.
\end{thm}
\begin{proof}
Put $p_A(t)={\mathbb P}(A\subset V_t)$ for a fixed cloud. A clock can
destroy the event in question only when it removes at least one member
of $A$, and when all of $A\cup e$ are alive. Hence
\[
 -p_A'(t)=\sum_{e,D\,:\,D\cap A\ne\emptyset}r_{eD}p_{A\cup e}(t).
\]
In vector notation $-p'=Lp$ with every entry of $L$ positive or zero.
Iterating gives
\[
 (-1)^k p^{(k)}(t)=L^k p(t)\ge0
\]
entrywise. The assertion follows from the Bernstein theorem on completely
monotone functions, as in Schilling, Song and Vondra\v cek \cite{SSV},
and from $p_A(0)=1$. For the last assertion sum over all singletons,
average over the starting cloud and divide by $E(\#V)$. Equivalently,
take a mixture of the conditional laws weighted by the starting count.
\end{proof}

For example, consider 2 overlapping pairs $\{1,2\},\{2,3\}$, removing
both participants at rates $a,b>0$. At the first event only a single
atom remains. Thus the mean count is $1+2e^{-(a+b)t}$. An independent
population in which a third of the atoms are permanently protected
gives the same normalized signal. In the first model the count is always
odd, and already its distribution distinguishes the models.

One can also see why the measure for a single fixed cloud has finite
support. Order the subsets by cardinality, so that $L$ is triangular.
With $P$ its characteristic polynomial, $P(-d/dt)p_A=0$ by
Cayley--Hamilton. Applying the same polynomial again gives
\[
 \int_0^\infty P(r)^2 e^{-rt}\,d\nu_A(r)=0\qquad(t>0).
\]
The support is therefore contained in the diagonal entries of $L$.
A random cloud need have no such common finite set.

How accurately could a small number of free rates mimic a decay of this
type? We consider equally spaced measurements, including the initial
one. The following estimate applies to every distribution of the rates.

\begin{prop}
Let $S(t)=\int_0^\infty e^{-rt}\,d\nu(r)$ for a probability measure
$\nu$. For $\Delta>0$ and $m\ge1$ there is a positive mixture $T$ of
at most $m$ exponentials of rates $r_j\ge0$, of total weight $1$, with
\[
 S(k\Delta)=T(k\Delta)\quad(0\le k<2m),\qquad
 0\le S(2m\Delta)-T(2m\Delta)\le4/16^m.
\]
The bound is independent of the sampling interval.
\end{prop}
\begin{proof}
Take the law $\mu$ of $X=e^{-r\Delta}$, so our readings are the
moments of $X$. If its support has at most $m$ points, keep the law.
Otherwise Gaussian quadrature gives $m$ nodes in $(0,1)$ and positive
weights exact through degree $2m-1$, see Gautschi \cite{Gau}. A node
$x$ corresponds to the rate $-\log(x)/\Delta$.

For the next moment let $p$ be the monic node polynomial. The difference
$x^{2m}-p(x)^2$ is integrated exactly. Hence the error is $\int p^2d\mu$.
By orthogonality this is the minimum over monic polynomials of degree
$m$. The test polynomial $2^{1-2m}T_m(2x-1)$, with $T_m$ the Chebyshev
polynomial of the first kind, has supremum norm $2^{1-2m}$ on $[0,1]$.
Squaring gives the assertion.
\end{proof}

In particular 12 free rates suffice for 24 readings and the next
discrepancy is at most $1.43\times10^{-14}$ of the initial signal.
Assigning these artificial rates to specific states of holmium would
require additional information. Also, the fixed cloud hypothesis can
fail, for instance during redistribution of the internal states. Our
next observations will use only the rates at the instant of preparation.

\section{Removing atoms}

Suppose a gas can be prepared repeatedly under the same conditions. We
choose a waiting time, keep it fixed, then select atoms at random and
start the clock. In probability this operation is called thinning.
Partial transfer of a controlled fraction of a trapped gas has been used
for imaging by Seroka et al.\ \cite{Seroka}. We specify what a control
of this kind would have to achieve here.

Label the classes $0,\ldots,F$. A realization before selection can include
positions and velocities, individual spin states, and a random number of
atoms. Conditional on it, write $a_p$ for the initial loss rate due to
atom $p$ alone and $b_{pq}$ for the initial expected number lost per unit
time due to the unordered pair $\{p,q\}$. For example, in the notation
of Section 2 we have
\[
 b_{pq}=r_{\{p,q\},\{p\}}+r_{\{p,q\},\{q\}}+2r_{\{p,q\},\{p,q\}}.
\]
We assume that the contributions add, have finite expected sum and are
unchanged for surviving participants by the removal of other atoms.
We assume differentiation of the mean at time zero is allowed, as holds
for fixed clouds under the integrability hypothesis by domination.

\begin{defn}
Write $\mu>0$ for the finite original mean count. The coefficients
$A_i$ and $W_{ij}$ are given by
\[
 A_i=\frac1\mu E\left(\sum_{p\ \mathrm{in}\ i}a_p\right),\qquad
 W_{ij}=\frac1\mu E\left(\sum_{\{p,q\}\ \mathrm{in}\ (i,j)} b_{pq}\right)
 \qquad (i\le j),
\]
where each unordered pair of distinct atoms occurs once, including
pairs within the same class.
\end{defn}

For $i=|m_F|$ this definition allows completely different rates for the
two signs. Even in the special case of a constant rate $b$ for pairs
in class $i$, their weight is $bE(N_i(N_i-1))/(2\mu)$, with $N_i$ the
random class population. In general we are recovering a contribution to
the initial loss, including the populations and the spatial overlaps.

\begin{thm}
Keep each atom independently with probability $x_i$ in class $i$,
conditional on the original cloud. Write $M_x(t)$ for the mean count
after retention and a further time $t$. Under the initial rate assumptions,
\[
 R(x)=-\frac{M_x'(0)}{\mu}=\sum_i A_ix_i+Q(x),\qquad
 Q(x)=\sum_{i\le j}W_{ij}x_ix_j.
\]
In particular $Q(x)=2R(x)-4R(x/2)$ for every $x\in[0,1]^{F+1}$.
\end{thm}
\begin{proof}
An atom contributes with probability $x_i$ and a pair contributes with
probability $x_ix_j$, also for $i=j$. Take conditional expectations
of the contributions, then average the result. The last formula follows
by homogeneity.
\end{proof}

This explains our convention for counting measurements. A reading of $Q$
usually costs 2 slopes of the mean count, each of which requires repeated
preparation. Normalizing both slopes by the same unthinned mean removes
a common gain. Normalizing by the count after each selection would
change the formula.

For a first experiment there is no need to distinguish spins. With
$x=u{\bf1}$, abbreviate $M_x$ by $M_u$. As $M_u(0)=u\mu$, we obtain
\[
 h(u)=-\frac{M_u'(0)}{M_u(0)}=A+uB,\qquad
 A=\sum_i A_i,\quad B=\sum_{i\le j}W_{ij}.
\]
In particular the total initial pair contribution is
\[
 \boxed{\quad B=2\big(h(1)-h(1/2)\big).\quad}
\]
A quarter retention provides the check $2h(1/4)=3h(1/2)-h(1)$.
A three-body term would add a multiple of $u^2$ to $h(u)$. A dependence
of the temperature or the state composition on the removal pulse can
also spoil this test.

The slope at the origin is a limiting quantity. For the loss clocks of
Section 2 we can give a conservative bound from a single short interval.

\begin{prop}
Suppose every clock involves at most $2$ atoms and the sum of rates of
clocks removing any given atom is at most $\Lambda>0$ in every cloud.
For $\delta>0$ put
\[
 d_\delta(u)=\frac{1-M_u(\delta)/M_u(0)}{\delta},\qquad
 g_\delta=\frac{1-e^{-2\Lambda\delta}}{2\Lambda\delta}.
\]
Then $g_\delta h(u)\le d_\delta(u)\le h(u)$ for $0<u\le1$. In particular
$2(d_\delta(1)-d_\delta(1/2)/g_\delta)$ is a lower bound for $B$.
\end{prop}
\begin{proof}
Condition on the thinned cloud. A clock initially available remains
available at time $t$ with probability at least $e^{-2\Lambda t}$.
Indeed it suffices that none of the clocks removing any of its
participants has rung. No clock can become newly available.
Multiply these bounds by the initial contributions, sum and integrate
from $0$ to $\delta$. Averaging and dividing by $\delta M_u(0)$ gives
the 2 inequalities. Use opposite ends of the intervals for the difference.
\end{proof}

The one-body rate can be large enough to obscure the last lower bound.
There is a direct way to eliminate this background, valid at any delay.
We use the clocks of Section 2 with at most 2 participants, allowing a
random finite cloud with finite positive mean and finite mean initial
loss. Conditional on the original cloud, the uniform retention is
independent from atom to atom and independent of the clocks. Write
\[
 S(u,t)=\frac{M_u(t)}{u\mu},\qquad d_t(u)=\frac{1-S(u,t)}t .
\]

\begin{thm}
For $0<u,v\le1$ and $t>0$ the initial pair contribution $B$ satisfies
\[
 -vB\le d_t(u)-d_t(v)\le uB.
\]
If also the rate of removal of each atom is bounded by $\Lambda>0$,
put $x=\Lambda t$ and $\psi(x)=1-\log(\cosh x)/x$. Then
\[
 d_t(1)-d_t(v)\ge e^{-x}\big(\psi(x)-v\big) B
\]
whenever $0<v\le\psi(x)$. In particular, if $v<\psi(x)$ the strict
inequality $d_t(1)>d_t(v)$ is equivalent to $B>0$.
\end{thm}
\begin{proof}
Fix the original cloud and retain a specified atom $p$. Let $c_{pj}$
sum the rates of pair clocks involving $j$ that remove $p$, and put
$c_p=\sum_{j\ne p}c_{pj}$. Thus $E(\sum_p c_p)=\mu B$. Suppress all
clocks removing $p$, leaving those which require $p$ but only remove
its partner. Let $T_j$ be the time spent by $j$ in this modified cloud
up to time $t$, with $T_j=0$ if $j$ was discarded initially.

The suppressed clocks are independent of this evolution. The probability
$q_p(u)$ that $p$ survives conditional on its retention is therefore
\[
 q_p(u)=e^{-a_pt} E_u\left(\exp\left(-\sum_{j\ne p}c_{pj}T_j\right)\right).
\]
Indeed up to the first effective ring of a suppressed clock the two
systems agree. Since $E_u(T_j)\le ut$, Jensen's inequality gives
\[
 e^{-a_pt-uc_pt}\le q_p(u)\le e^{-a_pt}.
\]
In particular $0\le e^{-a_pt}-q_p(u)\le uc_pt$. Now
$S(u,t)=E(\sum_p q_p(u))/\mu$. Subtract the same one-body background
for both retentions and average to obtain the first assertion.

For the other assertion take $u=1$. Assume $c_p>0$, since otherwise
the background is exact. The time $T_j$ dominates the minimum of $t$
and an exponential time of rate $\Lambda$. Indeed no removal of $j$
is possible before one of its removal clocks rings. Hence
\[
 E_1(e^{-\Lambda T_j})\le
 e^{-2x}+\int_0^t\Lambda e^{-2\Lambda s}\,ds
 =\frac{1+e^{-2x}}2=e^{-x\psi(x)}.
\]
By convexity of the exponential, followed by concavity of the power
$c_p/\Lambda\le1$, we obtain
\[
 e^{a_pt}q_p(1)
 \le\sum_{j\ne p}\frac{c_{pj}}{c_p}E_1(e^{-c_pT_j})
 \le\sum_{j\ne p}\frac{c_{pj}}{c_p}
           \left(E_1(e^{-\Lambda T_j})\right)^{c_p/\Lambda}
 \le e^{-c_pt\psi(x)}.
\]
Compare with the lower bound on $q_p(v)$. As $a_p+c_p\le\Lambda$ and
$v\le\psi(x)\le1$, the mean value theorem gives
\[
 q_p(v)-q_p(1)\ge e^{-x}c_pt\big(\psi(x)-v\big).
\]
Summing and averaging proves the assertion.
\end{proof}

Since $\log\cosh x$ is strictly convex and vanishes at zero, $\psi$
decreases from 1 to 0. Thus at any fixed delay a sufficiently small
second retention will separate the 2 hypotheses in exact arithmetic.
The roots of $\psi(x)=1/2$ and $\psi(x)=1/4$ are about $1.219$ and
$2.756$, respectively. Applying the same argument to the half cloud,
whose pair contribution per retained atom is $B/2$, we obtain
\[
 d_t(1)>d_t(1/2)>d_t(1/4)
\]
for $B>0$ and $\psi(x)>1/2$. This uses the fact that 2 successive
independent selections of fraction $1/2$ give a quarter cloud.

For a more precise estimate of $B$ we shall use all 3 readings at a
common short delay. We keep the same clock assumptions, including
the uniform bound $\Lambda$.

\begin{lem}
In this model, for $x=\Lambda t<1$ and $0<u\le1$ we have an absolutely
convergent expansion
\[
 S(u,t)=\sum_{k\ge0}(-u)^k a_k(t),\qquad
 0\le a_{k+1}(t)\le x a_k(t).
\]
The coefficient of the first power satisfies
\[
 e^{-x}\frac{1-e^{-x}}x\,Bt\le a_1(t)\le Bt,
\]
where $B$ is the initial pair contribution per original mean atom.
\end{lem}
\begin{proof}
Condition on the cloud before selection. Let $p_A(t)$ be the probability
that all members of $A$ remain, including the requirement of surviving
the initial thinning. Group the terms of the equation in Section 2
according to the atom outside $A$, if any. This gives
\[
 -p_A'=\lambda_Ap_A+\sum_{j\notin A} b_{Aj}p_{A\cup\{j\}},
 \qquad p_A(0)=u^{\#A}.
\]
Here $\lambda_A$ sums the rates of clocks entirely within $A$, and
$b_{Aj}$ sums the rates of clocks involving $j$ and removing a member
of $A$. Thus $\lambda_A$ increases under inclusion, with
\[
 \lambda_A\le(\#A)\Lambda,\qquad
 \sum_{j\notin A}b_{Aj}\le(\#A)\Lambda .
\]

Start at a singleton $A_0$ and iterate variation of constants. Each
step adds one atom, so the expansion terminates for a fixed cloud. A
chain $A_0\subset\cdots\subset A_k$, with $A_i=A_{i-1}\cup\{j_i\}$,
contributes $u(-u)^k$ times $\prod_{i=1}^k b_{A_{i-1}j_i}$ times
\[
 e^{-\lambda_0t}\int_{t\ge s_1\ge\cdots\ge s_k\ge0}
 \exp\left(-\sum_{i=1}^k(\lambda_i-\lambda_{i-1})s_i\right)
 ds_1\cdots ds_k,
 \qquad \lambda_i=\lambda_{A_i}.
\]
Sum the coefficients over starting atoms, average over the original
cloud and divide by $\mu$. These are the $a_k(t)$, with $a_0(t)\le1$.

For a chain of length $k\ge1$ the weighted mean of $s_k$ in this integral
is at most $t/(k+1)$. Indeed the affine change
\[
 s_i\longmapsto z+(1-z/t)s_i,\qquad 0\le z\le t,
\]
maps the simplex onto its part with $s_k\ge z$, with Jacobian
$(1-z/t)^k$. Each coordinate increases, so the integrand can only
decrease. Integrating the resulting bound on the tail probability
from $0$ to $t$ gives the assertion.

On appending a step, the sum of the new rates is at most $(k+1)\Lambda$.
The new integral has an extra factor bounded by $s_k$, since the
additional exponential is at most one. For $k=0$ the extra factor is
at most $t$. This proves $a_{k+1}\le x a_k$, justifying the averaging
of the expansion even for unbounded initial counts.

For $k=1$ the rates summed over starting singletons count each pair
event once per atom removed. Their expected sum is $\mu B$. Since
$\lambda_0\le\Lambda$ and $\lambda_1\le2\Lambda$, the time integral
including its prefactor lies between
\[
 \int_0^t e^{-\Lambda(t-s)-2\Lambda s}\,ds
 =t e^{-x}\frac{1-e^{-x}}x
 \quad\text{and}\quad t.
\]
This gives both bounds for $a_1$.
\end{proof}

The combination $d_t(1)-3d_t(1/2)+2d_t(1/4)$ vanishes on affine
functions of the retention. Its sign at positive time tells us how to
correct the estimate obtained from 2 fractions.

\begin{thm}
For the fixed one-body and pair clocks above, assume $0<x=\Lambda t<4/7$.
With $d_t(u)=(1-M_u(t)/(u\mu))/t$ put
\[
 \begin{split}
 C_t&=d_t(1)-3d_t(1/2)+2d_t(1/4),\\
 R_t&=-2d_t(1)+10d_t(1/2)-8d_t(1/4).
 \end{split}
\]
Then the initial pair contribution $B$ satisfies
\[
 C_t\le0,\qquad
 \left(1-\frac{7x^2}8\right)e^{-x}\frac{1-e^{-x}}x B
 \le R_t\le B .
\]
If $B>0$ then $d_t(1)>d_t(1/2)>d_t(1/4)$. If $B=0$ the $3$ readings
are equal.
\end{thm}
\begin{proof}
The ordering follows from Theorem 3.4 since $x<4/7$ implies
$\psi(x)>1/2$ by $\log\cosh x\le x^2/2$. When $B=0$ the same theorem
gives equality. Abbreviate $a_k(t)$ by $a_k$. Substitution gives
\[
 \begin{split}
 tC_t&=\sum_{k\ge2}(-1)^{k+1}
           (1-2^{-k})(1-2^{1-k})a_k,\\
 tR_t&=a_1+\sum_{k\ge3}(-1)^k
           2(1-2^{-k})(1-2^{2-k})a_k .
 \end{split}
\]
In each series the ratio of successive multipliers of $a_k$ in absolute
value decreases with $k$, since each factor has the form $1-c2^{-k}$
with $c>0$. The initial ratios are $7/4$ and $45/28$, respectively.
Consequently both sums start with a negative term and have decreasing
magnitudes, with the convention that a zero term ends the series.
In particular $C_t\le0$ and
\[
 a_1-\frac78a_3\le tR_t\le a_1.
\]
Use $a_3\le x^2a_1$ and the estimates for $a_1$ in the lemma.
\end{proof}

In particular we have the exact identity
\[
 R_t=2\big(d_t(1)-d_t(1/2)\big)-4C_t .
\]
The correction raises the lower bound on $B$ whenever $C_t<0$.
In return the subtraction is more sensitive to noise. If each reading
has simultaneous absolute error at most $\eta$, the errors in $C_t$
and $R_t$ are bounded by $6\eta$ and $20\eta$, respectively.

The strict sign has a simple interpretation. Call a pair active if it
has a clock of positive rate. A shared atom can disable a second pair
by leaving in a collision with the first.

\begin{cor}
Under the assumptions of the theorem, $C_t<0$ precisely when with positive
probability there are $2$ distinct active pairs sharing an atom which at
least one of the pairs can remove. In the absence of such pairs, $d_t(u)$
is affine in $u$ at every $t>0$.
\end{cor}
\begin{proof}
The alternating estimate is strict precisely when $a_2>0$. For a
chain of length 2 the first step selects an active pair, starting at an
atom it can remove. The next step uses an outside atom in a pair which
can remove a member of the first pair. Conversely, put the pair which
can remove the shared atom second and start at a removable member
of the other pair. This gives a positive term of $a_2$. Without such chains there are no longer chains either. The conditional
expansion then terminates after degree one for every time. Averaging
preserves this affine dependence, since $a_0\le1$ and $a_1\le Bt$.
\end{proof}

For example, the negative sign of $C_t$ can arise entirely from binary
losses. A strictly positive value beyond the error bound would challenge
the fixed-clock assumptions or the preparation. An initial fractional rate
$A+uB+u^2H$ would give $\lim_{t\downarrow0} C_t=3H/8$.

The restriction on observation time has a real purpose. The following
example also explains why the loss of just one participant in a collision
deserves attention.

\begin{prop}
There is a fixed cloud of $7$ atoms with pair clocks alone and $B>0$
for which the sign of $d_t(1)-d_t(1/2)$ changes exactly once on
$0<t<\infty$, from positive to negative.
\end{prop}
\begin{proof}
Call the atoms $0,1,\ldots,6$. The pair $\{0,1\}$ removes atom 1 at
rate 5. Each pair $\{1,j\}$ with $2\le j\le6$ removes $j$ at rate 1.
No other clocks act. Thus $B=(5+5)/7>0$.

Write $z=e^{-t}$. The expected loss of atom 1 is $u^2(1-z^5)$. If
atom 1 and a target $j$ are retained but 0 is absent, the target leaves
by time $t$ with probability $1-z$. If all 3 are retained, its removal
must precede that of atom 1. This has probability
\[
 \int_0^t e^{-s}e^{-5s}\,ds=\frac{1-z^6}{6}
\]
by time $t$. Summing these contributions and dividing by the original
thinned mean $7u$ gives
\[
 7t\,d_t(u)=u(1-z^5)+5u\left((1-u)(1-z)+\frac{u}{6}(1-z^6)\right).
\]
In particular the limits of $t\,d_t(u)$ at $u=1$ and $u=1/2$, as
$t\to\infty$, are $11/42$ and $47/168$, respectively. To count the
sign changes, subtract the 2 formulas. We obtain
\[
 56t\big(d_t(1)-d_t(1/2)\big)=-1+10z-4z^5-5z^6 .
\]
This polynomial is strictly concave on $0<z<1$, vanishes at 1 and
has a root between $0.1$ and $0.100005$ by substitution. Since $z$
decreases with time, the asserted sign change follows.
\end{proof}

The arrows below point to the atom removed, with rate 5 in orange and
rate 1 in green. The graph gives the difference between the fractions
lost in the full and half clouds, in percentage points.
\begin{center}
\begin{tikzpicture}[font=\small]
\begin{scope}[x=1.1cm,y=.87cm]
\node[draw=rust,circle,inner sep=2pt] (a) at (0,0) {0};
\node[draw=sea,circle,inner sep=2pt] (b) at (1.1,0) {1};
\draw[->,rust,thick] (a)--(b);
\foreach \i/\y in {2/2,3/1,4/0,5/-1,6/-2}{
 \node[draw=sea,circle,inner sep=2pt] (c\i) at (2.65,\y) {\i};
 \draw[->,sea,thick] (b)--(c\i);}
\end{scope}
\begin{scope}[shift={(4.85cm,-1.05cm)},x=2.16cm,y=.32cm]
\foreach \y in {-2,0,2,4,6,8}{
 \draw[black!14] (0,\y)--(4,\y);
 \node[left] at (0,\y) {$\y$};}
\draw[black!45] (0,0)--(4,0);
\foreach \x in {0,1,2,3,4}{\node[below] at (\x,-2) {$\x$};}
\node[below right] at (4,-2) {$t$};
\draw[sea,thick] plot coordinates {
(0.0000000,0.0000000) (0.0200000,1.3357766) (0.0400000,2.4997001) (0.0600000,3.5106979)
(0.0800000,4.3856541) (0.1000000,5.1396310) (0.1200000,5.7860653) (0.1400000,6.3369438)
(0.1600000,6.8029600) (0.1800000,7.1936533) (0.2000000,7.5175334) (0.2200000,7.7821913)
(0.2400000,7.9943982) (0.2600000,8.1601934) (0.2800000,8.2849637) (0.3000000,8.3735127)
(0.3200000,8.4301241) (0.3400000,8.4586171) (0.3600000,8.4623966) (0.3800000,8.4444975)
(0.4000000,8.4076242) (0.4200000,8.3541865) (0.4400000,8.2863308) (0.4600000,8.2059683)
(0.4800000,8.1148005) (0.5000000,8.0143415) (0.5200000,7.9059381) (0.5400000,7.7907875)
(0.5600000,7.6699537) (0.5800000,7.5443817) (0.6000000,7.4149098) (0.6200000,7.2822817)
(0.6400000,7.1471561) (0.6600000,7.0101163) (0.6800000,6.8716777) (0.7000000,6.7322958)
(0.7200000,6.5923719) (0.7400000,6.4522596) (0.7600000,6.3122694) (0.7800000,6.1726739)
(0.8000000,6.0337113) (0.8200000,5.8955896) (0.8400000,5.7584896) (0.8600000,5.6225680)
(0.8800000,5.4879600) (0.9000000,5.3547816) (0.9200000,5.2231318) (0.9400000,5.0930945)
(0.9600000,4.9647398) (0.9800000,4.8381263) (1.0000000,4.7133015) (1.0200000,4.5903038)
(1.0400000,4.4691630) (1.0600000,4.3499016) (1.0800000,4.2325355) (1.1000000,4.1170748)
(1.1200000,4.0035246) (1.1400000,3.8918854) (1.1600000,3.7821538) (1.1800000,3.6743228)
(1.2000000,3.5683825) (1.2200000,3.4643203) (1.2400000,3.3621215) (1.2600000,3.2617691)
(1.2800000,3.1632445) (1.3000000,3.0665277) (1.3200000,2.9715974) (1.3400000,2.8784312)
(1.3600000,2.7870060) (1.3800000,2.6972977) (1.4000000,2.6092817) (1.4200000,2.5229331)
(1.4400000,2.4382264) (1.4600000,2.3551360) (1.4800000,2.2736360) (1.5000000,2.1937004)
(1.5200000,2.1153032) (1.5400000,2.0384184) (1.5600000,1.9630201) (1.5800000,1.8890825)
(1.6000000,1.8165798) (1.6200000,1.7454866) (1.6400000,1.6757775) (1.6600000,1.6074276)
(1.6800000,1.5404120) (1.7000000,1.4747063) (1.7200000,1.4102861) (1.7400000,1.3471276)
(1.7600000,1.2852072) (1.7800000,1.2245016) (1.8000000,1.1649879) (1.8200000,1.1066435)
(1.8400000,1.0494462) (1.8600000,0.9933740) (1.8800000,0.9384054) (1.9000000,0.8845193)
(1.9200000,0.8316947) (1.9400000,0.7799113) (1.9600000,0.7291488) (1.9800000,0.6793876)
(2.0000000,0.6306081) (2.0200000,0.5827912) (2.0400000,0.5359183) (2.0600000,0.4899710)
(2.0800000,0.4449310) (2.1000000,0.4007809) (2.1200000,0.3575030) (2.1400000,0.3150803)
(2.1600000,0.2734962) (2.1800000,0.2327340) (2.2000000,0.1927777) (2.2200000,0.1536115)
(2.2400000,0.1152198) (2.2600000,0.0775873) (2.2800000,0.0406992) (2.3000000,0.0045408)
(2.3200000,-0.0309023) (2.3400000,-0.0656443) (2.3600000,-0.0996988) (2.3800000,-0.1330795)
(2.4000000,-0.1657997) (2.4200000,-0.1978724) (2.4400000,-0.2293104) (2.4600000,-0.2601261)
(2.4800000,-0.2903320) (2.5000000,-0.3199401) (2.5200000,-0.3489621) (2.5400000,-0.3774097)
(2.5600000,-0.4052941) (2.5800000,-0.4326266) (2.6000000,-0.4594180) (2.6200000,-0.4856791)
(2.6400000,-0.5114203) (2.6600000,-0.5366519) (2.6800000,-0.5613840) (2.7000000,-0.5856265)
(2.7200000,-0.6093890) (2.7400000,-0.6326810) (2.7600000,-0.6555120) (2.7800000,-0.6778909)
(2.8000000,-0.6998267) (2.8200000,-0.7213282) (2.8400000,-0.7424040) (2.8600000,-0.7630626)
(2.8800000,-0.7833121) (2.9000000,-0.8031606) (2.9200000,-0.8226162) (2.9400000,-0.8416866)
(2.9600000,-0.8603793) (2.9800000,-0.8787020) (3.0000000,-0.8966618) (3.0200000,-0.9142661)
(3.0400000,-0.9315217) (3.0600000,-0.9484357) (3.0800000,-0.9650148) (3.1000000,-0.9812656)
(3.1200000,-0.9971947) (3.1400000,-1.0128083) (3.1600000,-1.0281128) (3.1800000,-1.0431142)
(3.2000000,-1.0578186) (3.2200000,-1.0722319) (3.2400000,-1.0863597) (3.2600000,-1.1002078)
(3.2800000,-1.1137817) (3.3000000,-1.1270868) (3.3200000,-1.1401285) (3.3400000,-1.1529119)
(3.3600000,-1.1654422) (3.3800000,-1.1777244) (3.4000000,-1.1897633) (3.4200000,-1.2015639)
(3.4400000,-1.2131309) (3.4600000,-1.2244688) (3.4800000,-1.2355822) (3.5000000,-1.2464755)
(3.5200000,-1.2571531) (3.5400000,-1.2676193) (3.5600000,-1.2778783) (3.5800000,-1.2879341)
(3.6000000,-1.2977908) (3.6200000,-1.3074523) (3.6400000,-1.3169225) (3.6600000,-1.3262052)
(3.6800000,-1.3353041) (3.7000000,-1.3442228) (3.7200000,-1.3529649) (3.7400000,-1.3615339)
(3.7600000,-1.3699333) (3.7800000,-1.3781663) (3.8000000,-1.3862363) (3.8200000,-1.3941464)
(3.8400000,-1.4019000) (3.8600000,-1.4095000) (3.8800000,-1.4169496) (3.9000000,-1.4242516)
(3.9200000,-1.4314090) (3.9400000,-1.4384248) (3.9600000,-1.4453015) (3.9800000,-1.4520422)
(4.0000000,-1.4586493)
};
\fill[rust] (2.30254,0) circle (1.9pt);
\node[rust,above right] at (2.30254,0) {$t\simeq2.303$};
\end{scope}
\end{tikzpicture}
\end{center}
The mechanism is simple. Retaining atom 0 increases the chance of
losing atom 1, but protects the 5 targets against subsequent loss.
This protection matters only after there has been time for a second
collision. In particular a comparison made at a single long delay can
even give the wrong sign.

There is a version with an earlier reversal in units of $\Lambda^{-1}$.
Let the guard remove atom 1 at rate one, and let atom 1 remove each
of $n$ targets at rate $\varepsilon\le1$. We can take $\Lambda=1$,
since the clocks of the targets do not remove atom 1. At $t=x$ write
$F(b)=1-e^{-bx}$. The same conditioning gives
\[
 4(n+2)t\big(d_t(1)-d_t(1/2)\big)
 =2F(1)+n\left(\frac{3\varepsilon}{1+\varepsilon}F(1+\varepsilon)
                          -F(\varepsilon)\right).
\]
Dividing the parentheses by $\varepsilon$ gives a limit of
$3(1-e^{-x})-x$. Thus for every $x$ beyond the positive root
$2.821439\ldots$ of $3(1-e^{-x})=x$ we can reverse the ordering
by first taking $\varepsilon$ small and then $n$ large. This leaves
a gap between the sufficient time bound and the counterexamples.

In a homogeneous model we can even recover a collision rate at positive
times. Here is a way of doing this without knowing the initial count
distribution. It makes use of what happens to preparations containing
only one or 2 atoms.

\begin{prop}
Suppose the initial count $N$ has mean $\mu>0$ and $0<L=E(N(N-1))<\infty$.
Each atom leaves at rate $\alpha$ and each pair collides at rate
$\gamma>0$, removing $2$ atoms with probability $q$ and one otherwise.
Assume independent exponential clocks and no other dynamics. With
$S(u,t)=M_u(t)/(\mu u)$, extended by continuity to $u=0$, we have
\[
 S(0,t)=e^{-\alpha t},\qquad
 D(t)=-\partial_u\log S(0,t)
 =\frac{L(1+q)\gamma}{2\mu(\alpha+\gamma)}
       (1-e^{-(\alpha+\gamma)t}).
\]
Thus $S(0,t),D(t),D(2t)$ determine $\alpha,\gamma$ for each $t>0$.
\end{prop}
\begin{proof}
Write $m_j$ for the mean at time $t$ starting with $j$ atoms.
We have $m_1=e^{-\alpha t}$. The probability of still having both atoms
when starting with 2 is $e^{-(2\alpha+\gamma)t}$. Consequently
\[
 m_2'=-\alpha m_2-(1+q)\gamma e^{-(2\alpha+\gamma)t},\qquad
 m_2=e^{-\alpha t}\left(2-\frac{(1+q)\gamma}{\alpha+\gamma}
 (1-e^{-(\alpha+\gamma)t})\right).
\]
With $J$ the count after thinning, subtract $Jm_1$ from $m_J$. This
vanishes for $J=0,1$. For $J=2$ its expectation on that event is
$u^2 L(m_2-2m_1)/2+o(u^2)$. For $J\ge3$ the absolute value is at most
$J(J-1)$. Conditional on $N$, the expectation of the latter on $J\ge3$,
divided by $u^2$, tends to zero and is bounded by $N(N-1)$. This proves
\[
 M_u(t)=u\mu m_1+\frac{u^2L}{2}(m_2-2m_1)+o(u^2).
\]
Division gives the formula for $D$, and finally
\[
 \gamma=-\frac1t\log\left(\frac{D(2t)}{D(t)}-1\right)-\alpha .
 \qedhere
\]
\end{proof}

The prefactor still contains the product $L(1+q)/\mu$. The last
experiment requires an extrapolation in the retention probability and
a homogeneous gas in the sense of the rate assumptions. For holmium we
will keep the more general $W_{ij}$ and address the question of how to
distinguish them.

\section{Microwave selection}

The ground electronic level of $^{165}{\rm Ho}$ has angular momentum
$J=15/2$ and the nucleus has spin $I=7/2$. By angular momentum addition
the hyperfine multiplets are
\[
 V_{15/2}\otimes V_{7/2}=V_4\oplus V_5\oplus\cdots\oplus V_{11}.
\]
The lowest multiplet at zero field is $F=4$. The cooling transition used
by Miao et al.\ \cite{Miao} starts at the other end, $F=11$. We consider
a microwave field tuned near the $11\leftrightarrow10$ separation,
approximately $8.28$ GHz, see \cite{Ho}. Miao \cite[Eq.~6.10 and
Fig.~6.3]{Thesis} discusses microwave coupling of the hyperfine states.

Take the axis of linear polarization for the $z$ axis and use dimensionless
angular momenta. With electronic and nuclear coefficients $g,r$ in
the convention of \cite{Ho}, the coupling is proportional to
\[
 gJ_z-rI_z=(g+r)J_z-rF_z .
\]
The last term has no matrix element between adjacent multiplets. The
first term preserves $m=m_F$. The standard angular momentum formula
of Varshalovich, Moskalev and Khersonskii \cite{VMK}, in the form of
\cite[Proposition 1.2]{Ho}, is
\[
 |\langle F-1,m|J_z|F,m\rangle|
 =\frac{\sqrt{((K+1)^2-F^2)(F^2-d^2)}}{2F\sqrt{4F^2-1}}
      \sqrt{F^2-m^2},\qquad K=J+I,\quad d=J-I.
\]
Thus the only dependence on $m$ in the transition amplitude is the
last square root. The states $m=\pm F$ have no partners.

We specify the idealization. Start in the upper multiplet, incoherent in
the magnetic basis, and isolate this hyperfine line. Work in the rotating
wave approximation with a common detuning and a uniform field. Neglect
motion, losses, dephasing and interaction between atoms during the pulse.
Absorb the common factor in an angular frequency $\Omega>0$. In the
block $i=|m|<F$ the Hamiltonian in the rotating frame is
\[
 H_i(t)=\frac{\hbar}{2}
 \begin{pmatrix}
 \Delta(t)&\Omega\sqrt{D_i}\\
 \Omega\sqrt{D_i}&-\Delta(t)
 \end{pmatrix},\qquad D_i=F^2-i^2 .
\]
The upper state is the first coordinate in this basis. For this
Hamiltonian the 2 standard pulse shapes give the following selections.

\begin{prop}
With the initial state in $F$, the probabilities of finding the atom
again in $F$ are
\[
 \begin{array}{ll}
 x_i=z^{D_i},\quad z=\exp(-\pi\Omega^2/(2v))
    &\text{for }\Delta(t)=vt,\quad -\infty<t<\infty,\quad v>0,\\[2pt]
 w_i(s)=(1+\cos(s\sqrt{D_i}))/2
    &\text{for }\Delta=0\text{ during time }s/\Omega.
 \end{array}
\]
Both formulas include the uncoupled class $i=F$, with retention $1$.
\end{prop}
\begin{proof}
For the sweep, the diabatic survival probability of Zener \cite{Zener}
is the exponential of $-2\pi$ times the squared off-diagonal coupling in
angular units divided by the speed of separation of the diagonal entries
in the same units. This gives $\exp(-\pi\Omega^2 D_i/(2v))$.
The block decomposition is a simple instance of the degenerate
Landau--Zener problem of Vasilev, Ivanov and Vitanov \cite{VIV}.
On resonance the off-diagonal Pauli matrix squares to the identity.
Exponentiation gives amplitude $\cos(s\sqrt{D_i}/2)$ in the original
state. Square this amplitude to obtain the second assertion.
\end{proof}

To turn this transfer into a selection we need a second operation. For
$x_i$ we have to remove atoms in $F-1$, keeping those in $F$. To obtain
$1-x_i$ we must remove atoms in $F$ and return all the others to their
original magnetic states in $F$. An ideal adiabatic swap on the coupled
blocks would do the latter. The stretched states never enter this arm.
Both outputs must give the same subsequent loss law for atoms retained
from a given class.

This selection, followed if needed by independent uniform thinning,
is a proposed control. The self-repumping behavior discussed by Miao et
al.\ \cite{Miao} is a reason to check the selectivity of a removal beam.
For an actual sweep one would also need a frequency window broad compared
with the coupling and narrow compared with other lines, and a bias field
and light shifts compatible with the assumed common detuning. A change
in the energy distribution upon transfer would require separate controls.

For instance, in a weak axial bias field the magnetic factors are
$g_F=(g+r)(1/2+24/(F(F+1)))-r$. This follows by projecting $J$ onto
$F$ in each multiplet. With the constants of \cite[Section 6]{Ho} the
linear shift of the $11\leftrightarrow10$ line has magnitude
\[
 |m|\,|g_{11}-g_{10}|\,\frac{\mu_B}{h}
 \simeq |m|\cdot 60.86\ {\rm kHz/G}
\]
per unit field. At $0.1$ G the largest detuning from the $m=0$ line
is about $61$ kHz in ordinary frequency. We return to its effect in
Section 8.

In what follows $F$ can be any integer spin when we study the formulas
as mathematical families.

\section{Sums of squares}

Consider a table $W$ indexed by the unordered pairs
\[
 {\cal P}_F=\{(i,j):0\le i\le j\le F\},\qquad
 N_F=\#{\cal P}_F=(F+1)(F+2)/2.
\]
The entries are real since we want to compare 2 possible loss tables.
Write $Q_W(x)=\sum_{i\le j}W_{ij}x_ix_j$ and call the set of pairs with
$i^2+j^2=t$ the shell of $t$. Let $s_F$ be the number of nonempty shells.
The 2 sums we need are
\[
 C_t(W)=\sum_{i^2+j^2=t,\ i\le j} W_{ij},\qquad
 d_i(W)=2W_{ii}+\sum_{j<i}W_{ji}+\sum_{j>i}W_{ij}.
\]
Thus $d_i$ is the incident weight at $i$, counting a loop twice.

\begin{lem}
For $x_i=z^{F^2-i^2}$ the curves $Q_W(x),Q_W({\bf1}-x)$ on $0<z<1$
are equivalent to the $s_F$ shell sums $C_t$ and the $F+1$ incident sums
$d_i$.
\end{lem}
\begin{proof}
Indeed we have the 2 polynomial identities
\[
 Q_W(x)=\sum_t C_t z^{2F^2-t},\qquad
 Q_W(x)+Q_W({\bf1})-Q_W({\bf1}-x)=\sum_i d_i z^{F^2-i^2}.
\]
The constant $Q_W({\bf1})$ is the sum of the $C_t$. Each polynomial
has distinct exponents as indexed, including exponent zero. Read off
the coefficients, or use them to construct the curves.
\end{proof}

Replacing $F^2-i^2$ by $i^2$ reflects both lists of exponents and
preserves the answer. There is also a finite version. At any $s_F$
distinct points of $(0,1)$ the first polynomial determines its
coefficients. Indeed a nonzero polynomial with $s_F$ terms has at most
$s_F-1$ positive roots by Descartes' rule. Then $F+1$ complementary
readings suffice for the second polynomial. This argument concerns
uniqueness. A Vandermonde system on high powers of $z$ can be very
poorly conditioned.

We now need the exact dimension of a space of arithmetic functions.
Following Korec \cite{Korec} we call $f$ square-additive on $0,\ldots,F$ if
\[
 i^2+j^2=k^2+l^2\ \Longrightarrow\ f(i)+f(j)=f(k)+f(l)
\]
for indices in this interval. In additive combinatorics the map
$i^2\mapsto f(i)$ is a Freiman homomorphism of order 2 on
$\{0,1,4,\ldots,F^2\}$. For the linear algebra of such relations see
Konyagin and Lev \cite{KL}. We count the constants, so quotienting by
them decreases our dimension by one.

The following is the finite interval form of Korec's result
\cite[Lemma 2.2, Corollary 2.3 and Theorem 2.4]{Korec}. His descent
uses only smaller arguments, so it applies without extending the interval.
We include the calculation to specify the integer relations used below.

\begin{thm}[Korec]
For $F\ge6$ the real square-additive functions on $0,\ldots,F$ form
a space of dimension $6$. Restriction to $0,1,2,3,4,6$ is an isomorphism
onto $\mathbb R^6$. A basis consists of the functions
\[
 1,\quad i^2,\quad {\bf1}_{i\ {\rm odd}},\quad {\bf1}_{3\mid i},\quad
 {\bf1}_{i=2\ (4)},\quad\chi_5(i),
\]
where $\chi_5$ takes the values $0,1,-1,-1,1$ on the successive
residues modulo $5$.
\end{thm}
\begin{proof}
First use $0^2+5^2=3^2+4^2$ to determine $f(5)$. For every $n\ge7$
choose $a\in\{-2,-1,0,1,2\}$ with $3n+4a$ divisible by 5. Put
\[
 u=\frac{3n+4a}{5},\qquad v=\frac{4n-3a}{5}.
\]
Both numbers are integers since $4n-3a=3(3n+4a)\ (5)$.
We have $u^2+v^2=n^2+a^2$, with $|u|\le(3n+8)/5<n$ and
$|v|\le(4n+6)/5<n$. Consequently
\[
 f(n)=f(|u|)+f(|v|)-f(|a|).
\]
This proves the upper bound.

For the periodic functions in the statement, reduce the sum of squares
modulo $4,3,16,5$, respectively. For instance modulo 16 the residues
of squares are $0,1,4,9$. Sums involving precisely one 4 give $4,5,13$,
and 2 copies give 8. None of these residues occurs without a 4.
Modulo 5 the squares are $0,1,-1$ and their sum as integers lies between
$-2$ and $2$, hence is known from its residue. The first 2 periodic
functions count odd terms and multiples of 3 by the same reasoning.
Evaluating the 6 functions on the stated arguments gives the matrix
\[
 \begin{pmatrix}
 1&0&0&1&0&0\\
 1&1&1&0&0&1\\
 1&4&0&0&1&-1\\
 1&9&1&1&0&-1\\
 1&16&0&0&0&1\\
 1&36&0&1&1&1
 \end{pmatrix}.
\]
Its determinant has absolute value $120$. This proves independence
and finishes the proof.
\end{proof}

There is a related literature on functional equations restricted to
positive squares. Phong \cite[Lemma 1]{Phong} already uses several of the
equal sums which we encounter below. See also K\'atai and Phong
\cite[Lemmas 1--2]{KP} for the equation $f(A+B)=g(A)+h(B)$ on such sets.
Here zero has a physical meaning, since atoms with $m_F=0$ constitute
one of our classes. In particular the relation eliminating 5 uses zero.

We pass from relations on the class labels to relations on the pairs.
This passage also gives a way to construct the ambiguity without
evaluating a single microwave curve.

\begin{thm}
For $F\ge6$ the complementary sweeps have rank and nullity
\[
 r_F=s_F+F-5,\qquad k_F=N_F-s_F-F+5.
\]
There are $k_F$ integral tables which form a basis of the kernel over
the reals and generate its integer points freely over $\mathbb Z$.
They can be constructed by elimination in descending order of the class
labels, without division.
\end{thm}
\begin{proof}
The shell rows have disjoint supports. A linear combination
$\sum_i f(i)d_i$ has coefficient $f(i)+f(j)$ at the pair $(i,j)$, so it
belongs to the span of the shell rows precisely when $f$ is square-additive.
By Korec's theorem the additional rank is $F+1-6$. This gives the formulas.

For the construction, select in each shell the pair $b$ with the smallest
larger index, which is unique. For any other pair $e$ in the shell put
\[
 U_e=E_e-E_b ,
\]
where $E_e$ denotes the coordinate table. These differences are a
$\mathbb Z$-basis for the tables with zero shell sums, by inspection of
the entries away from the selected pairs.

For $n=5$ use the difference belonging to $e=(0,5)$. For
$n=7,\ldots,F$ use that belonging to $e=(|a|,n)$ in the descent above.
These differences $P_n$ exist because the shell contains a pair with
both indices smaller than $n$. Thus
\[
 d_n(P_n)=1,\qquad d_j(P_n)=0\quad(j>n).
\]
For each remaining $U_e$, start at the largest $n$ and subtract the
current value of $d_n$ times $P_n$. After all these operations, the
incident vector can be supported only on $0,1,2,3,4,6$. It is orthogonal
to the 6 vectors of values in Korec's theorem, since the shell sums are
still zero. Invertibility of the displayed matrix forces it to vanish.

The corrected differences retain an identity matrix in the coordinates
indexed by the nonselected, nonpivot pairs. Once these coordinates are
fixed, the triangular equations determine all pivot coefficients uniquely.
This proves both basis assertions.
\end{proof}

The use of a determinant of absolute value 120 might suggest exceptional
characteristics. In fact the integral elimination gives a stronger
conclusion. All the corrected differences have incident vector zero
over the integers, and the pivots are units. Reduction over any field
therefore gives the same rank for the formal shell and incidence matrix.
Evaluating polynomials on a finite field would be a separate question.

Here are the ranks and remaining numbers of free parameters for a few small spins.
\begin{center}
\begin{tabular}{@{}lrrrrrrrrrr@{}}
\toprule
$F$&4&5&6&7&8&9&10&11&12&13\\
\midrule
Pairs&15&21&28&36&45&55&66&78&91&105\\
Shells&15&20&27&34&42&51&61&71&83&94\\
Rank&15&21&28&36&45&55&66&77&90&102\\
Nullity&0&0&0&0&0&0&0&1&1&3\\
\bottomrule
\end{tabular}
\end{center}

The same matrix occurs in a kinetic problem where no selection is
performed. Assume now that the classes themselves obey closed rate
equations, with $p_i>0$, $\sum p_i=1$ and a symmetric interaction
matrix $K$. Write $L$ for a variable initial load and set
\[
 \dot n_i=-n_i\left(\lambda_i+\sum_j K_{ij}n_j\right),\qquad
 n_i(0)=Lp_i,\qquad S_L(t)=\frac1L\sum_i n_i(t).
\]
Closure can fail when one groups states by absolute magnetic quantum number.

\begin{prop}
Suppose $\lambda_i=a+bi^2$ with $a,b>0$ and $a/b$ nonintegral.
For known $p_i$ and $\lambda_i$ the map taking $K$ to the curve
$\partial_L S_L|_{L=0}$ has the rank of the complementary sweeps.
\end{prop}
\begin{proof}
The equations for $n_i/L$ are regular at $L=0$ and have solution
$p_i e^{-\lambda_i t}$ there. Differentiating and integrating gives
\[
 -\partial_L S_L(t)|_{L=0}
 =\sum_{i,j}\frac{K_{ij}p_i p_j}{\lambda_j}
 \left(e^{-\lambda_i t}-e^{-(\lambda_i+\lambda_j)t}\right).
\]
Set $U_{ij}=(2-\delta_{ij})K_{ij}p_ip_j/(\lambda_i\lambda_j)$
for $i\le j$. The coefficient at $\lambda_i$ is $\lambda_i d_i(U)/2$,
and that at $2a+bu$ for shell $u$ is $-(2a+bu)C_u(U)/2$.
The 2 frequency lists are disjoint by hypothesis. Distinct exponentials
are independent, and the rescaling from $K$ to $U$ is invertible.
\end{proof}

The quadratic dependence of the rates needs separate evidence. Section 4
makes no such assumption. Higher load derivatives could reveal more of $K$.

\section{The first ambiguity}

For the upper multiplet of holmium we can do the whole calculation by hand.

\begin{thm}
The complementary sweeps determine all pair weights for $0\le F\le10$.
At $F=11$ their kernel is the line spanned by the table $H$ given below.
Its entries are $+1$ and $-1$ on the respective lines, and zero elsewhere.
\begin{center}
\small
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$t$&25&50&65&85&100&125&130\\
\midrule
\color{sea}$+1$&$(3,4)$&$(5,5)$&$(1,8)$&$(6,7)$&$(0,10)$&$(2,11)$&$(7,9)$\\
\color{rust}$-1$&$(0,5)$&$(1,7)$&$(4,7)$&$(2,9)$&$(6,8)$&$(5,10)$&$(3,11)$\\
\bottomrule
\end{tabular}
\end{center}
The ambiguity persists for all $F\ge11$, even among strictly positive
tables.
\end{thm}
\begin{proof}
Add the entries of the list
\[
 0,1,4,9,16,25,36,49,64,81,100,121
\]
in unordered pairs, with repetition. The 7 columns in the statement
give all repeated sums. One quick verification is to insert each new
square $j^2$ in order. The sums $j^2+i^2$, $0\le i\le j$, which already
occurred at a smaller $j$ are as follows.
\begin{center}
\begin{tabular}{@{}crrrrrrrr@{}}
\toprule
$j$&$0$--$4$&5&6&7&8&9&10&11\\
\midrule
Old sums&none&25&none&50&65&85&100&125,130\\
\bottomrule
\end{tabular}
\end{center}
Hence there are $78-7=71$ shells. A table annihilated by their sums
is given by multiplying the columns of the signed table by numbers
$a,b,c,d,e,f,g$ in the order shown. The incident sums at $0,3,4,1,6,2$
give, respectively,
\[
 e=a,\qquad a=g,\qquad a=c,\qquad c=b,\qquad d=e,\qquad f=d .
\]
Conversely each incident sum of $H$ vanishes. At vertex 5 for example
we have $2-1-1=0$. Thus the kernel is exactly the indicated line.

For a smaller spin extend a kernel table by zeros to spin 11. The shell
and incident sums still vanish, and the $(2,11)$ entry forces the
multiplier to be zero. For a larger spin extend $H$ by zeros instead.
Adding a sufficiently small multiple of this extension to a strictly
positive table preserves strict positivity.
\end{proof}

Denote by $H^+,H^-$ the positive and negative parts, both with entries
0 and 1. Each gives a model with 7 contributing pairs. The models have
disjoint supports, agree for both sweeps and give total loss 7 at full
retention. They are realizable in the initial rate model by taking a
fixed cloud containing at least 2 atoms per class and assigning equal
rates within each class pair to produce the indicated totals.

More generally if $W^0$ is one solution of the measured equations, all
solutions are $W^0+\tau H$. Provided the unaffected entries are positive
or zero, the allowed interval is
\[
 -\min_{H_{ij}=1}W^0_{ij}\ \le\ \tau\ \le\
 \min_{H_{ij}=-1}W^0_{ij}.
\]
It may reduce to a point on the boundary. An additional measurement at
$x$ determines $\tau$ precisely when $Q_H(x)\ne0$. Let us determine how
large the denominator in this inversion can be.

\begin{thm}
At spin $11$ the range of $Q_H$ on the retention cube $[0,1]^{12}$ is
$[-9/4,3]$. A maximizing choice is to keep exactly the classes
$5,6,7,9$. Among changes of one class from full retention, only class
$5$ distinguishes the tables. More precisely
\[
 Q_H({\bf1}-\delta e_i)=\delta^2{\bf1}_{i=5}
\]
for each $0\le\delta\le1$, where $e_i$ denotes a coordinate vector.
\end{thm}
\begin{proof}
Since $d(H)=0$, polarization gives $Q_H({\bf1}-x)=Q_H(x)$.
The assertion on changing one class follows by inspecting the diagonal.
For the full range, arrange the 14 monomials as follows,
\[
 \begin{split}
 Q_H(x)={}&(x_0-x_5)(x_{10}-x_5)+(x_1-x_6)(x_8-x_7)\\
          &+(x_4-x_{11})(x_3-x_7)+(x_2-x_7)(x_{11}-x_9).
 \end{split}
\]
The expression is affine in $x_7$. It suffices to bound it at the
endpoints, and by complementation we need only consider $x_7=0$.
The first term lies in $[-1/4,1]$, since its minimum for fixed $x_5$
is $-x_5(1-x_5)$. The second lies in $[-1,1]$. The last line becomes
\[
 x_3x_4-x_2x_9+(x_2-x_3)x_{11}.
\]
At $x_{11}=0$ it is a difference of numbers in $[0,1]$. At $x_{11}=1$
it is $x_2(1-x_9)-x_3(1-x_4)$, with the same bound. Adding gives
the desired interval. The indicated choice attains 3. For the minimum
take $x_i=1$ for $i=3,6,8,10,11$, take $x_5=1/2$ and set all other
coordinates to zero. Continuity gives the whole interval.
\end{proof}

For example, suppressing class 5 by one half gives a signal difference
of only $1/4$ between the 2 tables $H^+,H^-$. Keeping $5,6,7,9$ gives
a difference 12 times as large. The next assertion concerns precisely
one further reading of the quadratic signal.

\begin{cor}
Suppose both curves are known exactly and the admissible interval of
$\tau$ has length at least $2\varepsilon/3$. With one additional
reading of $Q$ having absolute error at most $\varepsilon$, the smallest
worst case error for $\tau$ is $\varepsilon/3$ over all retention
profiles and estimators.
\end{cor}
\begin{proof}
Use a maximizing profile and subtract $Q_{W^0}(x)$ from the reading
before dividing by 3. Conversely take 2 parameters at distance
$2\varepsilon/3$. Their predictions at any profile differ by at most
$2\varepsilon$. The midpoint can be reported in either case.
\end{proof}

There is a second difficulty with sweeps. Even a parameter uniquely
determined by exact curves can be almost impossible to measure this way.
The following example uses only classes $0,\ldots,6$ and is independent
of the missing direction just found.

\begin{prop}
At spin $11$ there exist $2$ tables with entries greater than or equal
to zero whose $(1,1)$ entries differ by $1$, while each of their $2$
sweep curves differs uniformly by less than $2\times10^{-14}$. Their
incident sums are identical.
\end{prop}
\begin{proof}
Consider the signed table $U$ defined by the square of a linear form,
\[
 Q_U(x)=\left(\frac{462x_0-792x_1+495x_2-220x_3+
                         66x_4-12x_5+x_6}{792}\right)^2 .
\]
The coefficients in the numerator sum to zero. Thus $d(U)=0$, the
complement gives the same answer and the entry at $(1,1)$ is $1$. In particular this entry is untouched by $H$.

Write $z=e^{-t}$. The numerator on the first sweep is $e^{-121t}$
times a linear combination of $e^{i^2t}$ for $0\le i\le6$. For nodes
$b_i=i^2$, the coefficients are
\[
 c_i=\frac{12!}{2}\prod_{0\le j\le6,\ j\ne i}(b_i-b_j)^{-1}
     \qquad(0\le i\le6).
\]
This follows by multiplication, or by reading off the 7 integers above.
By the mean value theorem for divided differences, the combination
$\sum_i c_i e^{b_i t}$ equals $12!\,t^6e^{\xi t}/(2\cdot6!)$ for some
$0\le\xi\le36$. Therefore
\[
 |Q_U(x)|\le
 \left(\frac{12!}{2\cdot6!\cdot792}\right)^2 t^{12}e^{-170t}
 \le \left(\frac{12!}{2\cdot6!\cdot792}
               \left(\frac{6}{85e}\right)^6\right)^2
 < 2\times10^{-14}.
\]
Take the positive and negative parts of $U$ as the 2 tables.
\end{proof}

Even the optimal extra reading for $H$ presupposes that the other
directions have been resolved. The preceding example motivates using
a different pulse from the outset.

\section{Resonant pulses}

Let us keep the microwave frequency at resonance and vary the duration.
In the notation of Section 4 the retention probabilities for holmium are
\[
 w_i(s)=\frac{1+\cos(\omega_i s)}2,\qquad
 \omega_i=\sqrt{121-i^2},\qquad 0\le i\le11.
\]
There are only 11 moving coordinates. The remaining one, $w_{11}=1$,
will supply the constant function. The following table explains what
is special about the other 11 coordinates.
\begin{center}
\small
\begin{tabular}{@{}lrrrrrrrrrrr@{}}
\toprule
$i$&0&1&2&3&4&5&6&7&8&9&10\\
\midrule
$\omega_i^2$&121&120&117&112&105&96&85&72&57&40&21\\
Squarefree part&1&30&13&7&105&6&85&2&57&10&21\\
\bottomrule
\end{tabular}
\end{center}

In particular the nonzero $\omega_i$ are linearly independent over
$\mathbb Q$. We use here the classical independence of square roots of
distinct squarefree positive integers, including 1, see Besicovitch
\cite{Bes}. For completeness, adjoin the square roots of the primes
involved in succession. Inductively the products of distinct roots form a
basis, and changing their individual signs gives the automorphisms.
If the next prime had a square root in the preceding field, every sign
change would take it to itself or its negative. Such a simultaneous
eigenvector is a rational multiple of a single basis product, since
different products have different sign characters. Squaring contradicts
unique factorization. The extension therefore doubles the degree and
each previous sign choice extends with either sign on the new root.

\begin{thm}
For an integer $F\ge1$ put $\omega_i=\sqrt{F^2-i^2}$ and
$w_i(s)=(1+\cos(\omega_i s))/2$. Suppose the squarefree parts of
$\omega_i^2$ for $0\le i<F$ are distinct. Then $Q_W(w(s))$ determines
every entry of $W$. For $0<h<\pi/(2F)$ it suffices to take $s=kh$ with
$0\le k<1+F(F+1)$.
\end{thm}
\begin{proof}
Put $c_i=\cos(\omega_i s)$, with $c_F=w_F=1$. Then
$w_i=(c_F+c_i)/2$ for $i<F$, an invertible linear change of coordinates.
It induces an invertible change on quadratic forms.

In the $c$ coordinates the constant and the $F$ single cosines arise
from the products with $c_F$. For $i,j<F$ use
\[
 2c_i c_j=\cos((\omega_i+\omega_j)s)+\cos((\omega_i-\omega_j)s).
\]
Each sum frequency occurs in exactly one of these products, and none
can occur as an absolute difference, a singleton or zero. This follows
by comparing the coordinates in the rationally independent list
$\omega_0,\ldots,\omega_{F-1}$. Thus the product coefficients can be
read first, followed by the singletons and the constant.

Counting zero, singletons, doubles, sums of distinct frequencies and
positive differences, in that order, gives
\[
 1+F+F+2\binom F2=1+F(F+1)
\]
distinct frequencies $\nu$ in $[0,2F]$. The values $\cos(h\nu)$ are
distinct. The matrix of samples has entries
$\cos(kh\nu)=T_k(\cos(h\nu))$. This is an invertible polynomial
evaluation matrix since $T_k$ has degree $k$ with nonzero leading
coefficient. The sampled values therefore recover the cosine expansion.
\end{proof}

For holmium this gives 133 settings with $h=1/8$. The matrix for the
78 original unknowns has 78 independent rows among them. This existence
statement says little about the errors in a reconstruction.

An immediate consequence also applies when the complementary curves
have already been measured. We can approach the best possible extra
reading using a resonant pulse alone.

\begin{cor}
For $F=11$ the closure of the range of $Q_H(w(s))$ for $s\ge0$ is
$[-9/4,3]$. Except at a discrete set of pulse areas, a single additional
quadratic reading removes the ambiguity of the sweeps.
\end{cor}
\begin{proof}
By the continuous form of Kronecker's approximation theorem the phases
$(s\omega_i)_{i<11}$ are dense modulo $2\pi$ in the 11-dimensional torus.
Indeed every nonconstant Fourier character averages to zero along this ray,
since its frequency is a nonzero integer combination of the $\omega_i$.
Approximation by trigonometric polynomials gives the same averaging
assertion for continuous functions of mean zero and hence density.

The retention vectors are therefore dense on the face $x_{11}=1$.
This face contains the minimizing profile of Section 6 and the complement
of the maximizing one. The range assertion follows by continuity and
connectedness. The function is real analytic and not identically zero,
so its zeros are isolated.
\end{proof}

Here is a short part of this signal. The vertical scale gives the
difference between the quadratic readings for $H^+$ and $H^-$,
in the units of their individual nonzero entries.
\begin{center}
\begin{tikzpicture}[x=1.08cm,y=1.13cm,font=\small]
\foreach \y in {-1,0,1,1.6}{
 \draw[black!14] (0,\y)--(12,\y);
 \node[left] at (0,\y) {$\y$};}
\draw[black!45] (0,0)--(12,0);
\foreach \x in {0,2,4,6,8,10,12}{
 \draw[black!30] (\x,-1.42)--(\x,-1.32);
 \node[below] at (\x,-1.42) {$\x$};}
\node[right] at (12,-1.42) {$s$};
\draw[sea,thick,line join=round] plot coordinates {
(0,0.00000) (0.025,0.00000) (0.05,0.00000) (0.075,0.00000) (0.1,0.00001)
(0.125,0.00005) (0.15,0.00021) (0.175,0.00066) (0.2,0.00175) (0.225,0.00399)
(0.25,0.00811) (0.275,0.01501) (0.3,0.02557) (0.325,0.04054) (0.35,0.06024)
(0.375,0.08442) (0.4,0.11207) (0.425,0.14145) (0.45,0.17024) (0.475,0.19587)
(0.5,0.21596) (0.525,0.22884) (0.55,0.23400) (0.575,0.23230) (0.6,0.22607)
(0.625,0.21878) (0.65,0.21450) (0.675,0.21716) (0.7,0.22974) (0.725,0.25356)
(0.75,0.28788) (0.775,0.32974) (0.8,0.37438) (0.825,0.41588) (0.85,0.44820)
(0.875,0.46620) (0.9,0.46660) (0.925,0.44866) (0.95,0.41439) (0.975,0.36831)
(1,0.31671) (1.025,0.26667) (1.05,0.22480) (1.075,0.19620) (1.1,0.18351)
(1.125,0.18651) (1.15,0.20213) (1.175,0.22497) (1.2,0.24824) (1.225,0.26492)
(1.25,0.26904) (1.275,0.25678) (1.3,0.22732) (1.325,0.18328) (1.35,0.13055)
(1.375,0.07777) (1.4,0.03520) (1.425,0.01332) (1.45,0.02130) (1.475,0.06542)
(1.5,0.14776) (1.525,0.26545) (1.55,0.41041) (1.575,0.56997) (1.6,0.72819)
(1.625,0.86781) (1.65,0.97273) (1.675,1.03047) (1.7,1.03443) (1.725,0.98544)
(1.75,0.89228) (1.775,0.77090) (1.8,0.64250) (1.825,0.53045) (1.85,0.45659)
(1.875,0.43747) (1.9,0.48118) (1.925,0.58531) (1.95,0.73666) (1.975,0.91271)
(2,1.08488) (2.025,1.22301) (2.05,1.30052) (2.075,1.29908) (2.1,1.21230)
(2.125,1.04733) (2.15,0.82428) (2.175,0.57319) (2.2,0.32921) (2.225,0.12658)
(2.25,-0.00739) (2.275,-0.05733) (2.3,-0.02279) (2.325,0.08139) (2.35,0.22751)
(2.375,0.37987) (2.4,0.50130) (2.425,0.56005) (2.45,0.53595) (2.475,0.42458)
(2.5,0.23854) (2.525,0.00571) (2.55,-0.23549) (2.575,-0.44289) (2.6,-0.57818)
(2.625,-0.61412) (2.65,-0.53974) (2.675,-0.36279) (2.7,-0.10878) (2.725,0.18327)
(2.75,0.46747) (2.775,0.69913) (2.8,0.84254) (2.825,0.87720) (2.85,0.80130)
(2.875,0.63177) (2.9,0.40095) (2.925,0.15048) (2.95,-0.07632) (2.975,-0.24228)
(3,-0.32291) (3.025,-0.31027) (3.05,-0.21377) (3.075,-0.05756) (3.1,0.12472)
(3.125,0.29684) (3.15,0.42714) (3.175,0.49443) (3.2,0.49159) (3.225,0.42620)
(3.25,0.31816) (3.275,0.19477) (3.3,0.08459) (3.325,0.01112) (3.35,-0.01209)
(3.375,0.01585) (3.4,0.08335) (3.425,0.16923) (3.45,0.24771) (3.475,0.29434)
(3.5,0.29158) (3.525,0.23289) (3.55,0.12436) (3.575,-0.01641) (3.6,-0.16385)
(3.625,-0.28981) (3.65,-0.36942) (3.675,-0.38626) (3.7,-0.33582) (3.725,-0.22636)
(3.75,-0.07723) (3.775,0.08511) (3.8,0.23244) (3.825,0.34032) (3.85,0.39273)
(3.875,0.38474) (3.9,0.32290) (3.925,0.22315) (3.95,0.10696) (3.975,-0.00352)
(4,-0.09017) (4.025,-0.14245) (4.05,-0.15915) (4.075,-0.14797) (4.1,-0.12319)
(4.125,-0.10201) (4.15,-0.10039) (4.175,-0.12944) (4.2,-0.19297) (4.225,-0.28677)
(4.25,-0.39966) (4.275,-0.51594) (4.3,-0.61865) (4.325,-0.69288) (4.35,-0.72845)
(4.375,-0.72141) (4.4,-0.67421) (4.425,-0.59464) (4.45,-0.49395) (4.475,-0.38468)
(4.5,-0.27861) (4.525,-0.18543) (4.55,-0.11210) (4.575,-0.06291) (4.6,-0.04008)
(4.625,-0.04431) (4.65,-0.07515) (4.675,-0.13103) (4.7,-0.20868) (4.725,-0.30254)
(4.75,-0.40413) (4.775,-0.50206) (4.8,-0.58272) (4.825,-0.63187) (4.85,-0.63697)
(4.875,-0.58970) (4.9,-0.48826) (4.925,-0.33869) (4.95,-0.15495) (4.975,0.04266)
(5,0.23039) (5.025,0.38499) (5.05,0.48771) (5.075,0.52774) (5.1,0.50425)
(5.125,0.42654) (5.15,0.31223) (5.175,0.18383) (5.2,0.06434) (5.225,-0.02714)
(5.25,-0.07897) (5.275,-0.08875) (5.3,-0.06316) (5.325,-0.01585) (5.35,0.03628)
(5.375,0.07726) (5.4,0.09600) (5.425,0.08896) (5.45,0.06099) (5.475,0.02411)
(5.5,-0.00541) (5.525,-0.01111) (5.55,0.01952) (5.575,0.09165) (5.6,0.20146)
(5.625,0.33635) (5.65,0.47722) (5.675,0.60226) (5.7,0.69138) (5.725,0.73033)
(5.75,0.71367) (5.775,0.64581) (5.8,0.54005) (5.825,0.41575) (5.85,0.29427)
(5.875,0.19457) (5.9,0.12949) (5.925,0.10337) (5.95,0.11166) (5.975,0.14243)
(6,0.17949) (6.025,0.20644) (6.05,0.21064) (6.075,0.18639) (6.1,0.13642)
(6.125,0.07152) (6.15,0.00836) (6.175,-0.03419) (6.2,-0.03933) (6.225,0.00372)
(6.25,0.09664) (6.275,0.23090) (6.3,0.38844) (6.325,0.54434) (6.35,0.67100)
(6.375,0.74287) (6.4,0.74119) (6.425,0.65764) (6.45,0.49629) (6.475,0.27365)
(6.5,0.01649) (6.525,-0.24197) (6.55,-0.46699) (6.575,-0.62762) (6.6,-0.70142)
(6.625,-0.67795) (6.65,-0.56043) (6.675,-0.36532) (6.7,-0.11991) (6.725,0.14169)
(6.75,0.38357) (6.775,0.57318) (6.8,0.68598) (6.825,0.70872) (6.85,0.64098)
(6.875,0.49476) (6.9,0.29214) (6.925,0.06153) (6.95,-0.16691) (6.975,-0.36591)
(7,-0.51508) (7.025,-0.60358) (7.05,-0.63104) (7.075,-0.60681) (7.1,-0.54749)
(7.125,-0.47348) (7.15,-0.40495) (7.175,-0.35817) (7.2,-0.34272) (7.225,-0.35999)
(7.25,-0.40334) (7.275,-0.45972) (7.3,-0.51236) (7.325,-0.54414) (7.35,-0.54091)
(7.375,-0.49413) (7.4,-0.40249) (7.425,-0.27217) (7.45,-0.11585) (7.475,0.04946)
(7.5,0.20514) (7.525,0.33387) (7.55,0.42219) (7.575,0.46225) (7.6,0.45267)
(7.625,0.39827) (7.65,0.30893) (7.675,0.19788) (7.7,0.07963) (7.725,-0.03184)
(7.75,-0.12473) (7.775,-0.19028) (7.8,-0.22318) (7.825,-0.22141) (7.85,-0.18574)
(7.875,-0.11909) (7.9,-0.02598) (7.925,0.08780) (7.95,0.21529) (7.975,0.34823)
(8,0.47695) (8.025,0.59034) (8.05,0.67626) (8.075,0.72238) (8.1,0.71760)
(8.125,0.65383) (8.15,0.52792) (8.175,0.34342) (8.2,0.11162) (8.225,-0.14840)
(8.25,-0.41103) (8.275,-0.64668) (8.3,-0.82553) (8.325,-0.92185) (8.35,-0.91836)
(8.375,-0.80972) (8.4,-0.60449) (8.425,-0.32495) (8.45,-0.00457) (8.475,0.31659)
(8.5,0.59813) (8.525,0.80586) (8.55,0.91787) (8.575,0.92860) (8.6,0.85016)
(8.625,0.71048) (8.65,0.54834) (8.675,0.40615) (8.7,0.32173) (8.725,0.32065)
(8.75,0.41079) (8.775,0.58017) (8.8,0.79881) (8.825,1.02434) (8.85,1.21036)
(8.875,1.31610) (8.9,1.31517) (8.925,1.20185) (8.95,0.99324) (8.975,0.72683)
(9,0.45369) (9.025,0.22861) (9.05,0.09913) (9.075,0.09562) (9.1,0.22462)
(9.125,0.46674) (9.15,0.77986) (9.175,1.10689) (9.2,1.38668) (9.225,1.56582)
(9.25,1.60887) (9.275,1.50502) (9.3,1.26967) (9.325,0.94077) (9.35,0.57070)
(9.375,0.21542) (9.4,-0.07666) (9.425,-0.27374) (9.45,-0.36578) (9.475,-0.36470)
(9.5,-0.29967) (9.525,-0.20891) (9.55,-0.12976) (9.575,-0.08957) (9.6,-0.09940)
(9.625,-0.15207) (9.65,-0.22485) (9.675,-0.28624) (9.7,-0.30493) (9.725,-0.25899)
(9.75,-0.14277) (9.775,0.03002) (9.8,0.22806) (9.825,0.40864) (9.85,0.52697)
(9.875,0.54649) (9.9,0.44778) (9.925,0.23396) (9.95,-0.06877) (9.975,-0.41563)
(10,-0.75198) (10.025,-1.02427) (10.05,-1.19093) (10.075,-1.23067) (10.1,-1.14645)
(10.125,-0.96427) (10.15,-0.72702) (10.175,-0.48489) (10.2,-0.28441) (10.225,-0.15872)
(10.25,-0.12107) (10.275,-0.16301) (10.3,-0.25757) (10.325,-0.36658) (10.35,-0.45039)
(10.375,-0.47765) (10.4,-0.43293) (10.425,-0.32049) (10.45,-0.16330) (10.475,0.00236)
(10.5,0.13544) (10.525,0.19975) (10.55,0.17254) (10.575,0.05003) (10.6,-0.15131)
(10.625,-0.39801) (10.65,-0.64661) (10.675,-0.85267) (10.7,-0.98001) (10.725,-1.00786)
(10.75,-0.93461) (10.775,-0.77734) (10.8,-0.56735) (10.825,-0.34297) (10.85,-0.14116)
(10.875,0.00998) (10.9,0.09632) (10.925,0.11930) (10.95,0.09379) (10.975,0.04303)
(11,-0.00815) (11.025,-0.04008) (11.05,-0.04328) (11.075,-0.02074) (11.1,0.01322)
(11.125,0.03710) (11.15,0.02836) (11.175,-0.03001) (11.2,-0.14396) (11.225,-0.30545)
(11.25,-0.49265) (11.275,-0.67357) (11.3,-0.81213) (11.325,-0.87558) (11.35,-0.84152)
(11.375,-0.70309) (11.4,-0.47108) (11.425,-0.17258) (11.45,0.15363) (11.475,0.46405)
(11.5,0.71822) (11.525,0.88588) (11.55,0.95201) (11.575,0.91869) (11.6,0.80373)
(11.625,0.63621) (11.65,0.45016) (11.675,0.27752) (11.7,0.14213) (11.725,0.05569)
(11.75,0.01665) (11.775,0.01203) (11.8,0.02172) (11.825,0.02418) (11.85,0.00219)
(11.875,-0.05251) (11.9,-0.13691) (11.925,-0.23710) (11.95,-0.33136) (11.975,-0.39521)
(12,-0.40726)
};
\fill[rust] (9.25,1.6088693) circle (2.1pt);
\node[rust,above left] at (9.25,1.6088693) {$s=37/4$};
\end{tikzpicture}
\end{center}
For example, the pulse at $s=37/4$ gives $Q_H(w(s))$ between $1.60886$
and $1.60888$. This is the largest absolute response on the 384 point
grid used below. The upper endpoint 3 in the corollary has no associated
bound on waiting time.

To quantify the stability, give the data the root mean square norm
and the unordered coefficients the usual Euclidean norm. For $N$ samples
write
\[
 M_{k,(i,j)}=w_i(k/8)w_j(k/8),\qquad 0\le k<N,\quad 0\le i\le j\le11 .
\]
The inverse norm for least squares is the reciprocal of the smallest
singular value of $M/\sqrt N$. The following are numerical values rounded
to 2 decimal places, computed with the original quadratic columns.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
$N$&133&192&256&320&384&512\\
\midrule
Inverse norm&2210.71&123.05&78.02&34.91&26.62&25.19\\
\bottomrule
\end{tabular}
\end{center}
The improvement comes with an increase of the longest pulse duration.
The step matters too. Using 340 equally spaced points on $[0,383/8]$,
including both endpoints, gives a numerical inverse norm of $26.02$.
Here the step is $383/(8\cdot339)$, so the grid has changed.
We give an integer certificate for one of the bounds so the conclusion
does not depend on floating point singular values.

\begin{thm}
For $N=384$ and the resonant holmium pulse, least squares applied to
$Q_W(w(k/8))$ has Euclidean error at most $27\varepsilon$ in the $78$
weights for root mean square data error at most $\varepsilon$.
\end{thm}
\begin{proof}
The following finite calculation is implemented in \texttt{pulse.py}.
All rounding in the certificate is to the nearest integer multiple of
the stated mesh. For each angle $t=k\sqrt{121-i^2}/8$ divide by $1024$.
The reduced angle is less than one, and its square is rational. Evaluate
the Taylor polynomial of cosine through degree 24 exactly at this
angle, round to mesh $2^{-80}$ and clip to $[-1,1]$. Apply $y\mapsto
2y^2-1$ ten times with the same rounding and clipping.
The errors are bounded by
\[
 e_0=1/26!+2^{-81},\qquad e_{j+1}=4e_j+2^{-81},
 \qquad e_{10}<5.81\times10^{-19}.
\]
Indeed the map has Lipschitz constant 4 on the interval and clipping
cannot increase the error. Make the retention probabilities from these
cosines, multiply them in pairs and round the products to mesh $2^{-40}$.
Writing the resulting matrix as $B/2^{40}$ gives entrywise error at
most $\delta=e_{10}+2^{-41}<10^{-12}$.

For clarity the integer test is given here in full algorithmic form.
Start with
\[
 G=269^2 B^tB-100\cdot384\cdot2^{80}I_{78},\qquad d=1.
\]
For each successive index $k=1,\ldots,78$, record $p=G_{kk}$, replace
the trailing block simultaneously by
\[
 G_{ij}\ \longleftarrow\ (pG_{ij}-G_{ik}G_{kj})/d\qquad(i,j>k)
\]
and set $d=p$. The calculation gives 78 positive pivots and no remainder
in any division. These pivots are the leading principal minors by the
determinant identity for fraction-free elimination. Thus $G$ is positive
definite.

The normalized operator error is bounded by the normalized Frobenius
error $\sqrt{78}\delta$. We conclude that
\[
 \sigma_{\min}(M/\sqrt{384})\ge
 \sigma_{\min}(B/(2^{40}\sqrt{384}))-\sqrt{78}\delta
 >10/269-9\delta>1/27 .
\]
This gives the claimed least squares bound. The evaluation of $Q_H$
above uses the same cosine bounds before the final product rounding,
with error at most $14e_{10}$.
\end{proof}

If both raw readings used for $Q$ have root mean square errors at most
$\eta$, their combination can have error $6\eta$. In addition, suppose
every implemented retention probability for the quadratic measurements
differs from its prescribed value by at most $\xi$. Then
$|x_ix_j-y_iy_j|\le2\xi$ on the cube. For physical weights the quadratic
data error due to this common profile error is at most
$2\xi\sum_{i\le j}W_{ij}$. This estimate presumes the half-strength arm
really scales the implemented probabilities by $1/2$. Differential
errors in this arm can reintroduce the one-body signal.

The favorable arithmetic of the resonant pulse can fail for other spins.
For $F=8$, the frequencies at $i=2,7$ are $\sqrt{60},\sqrt{15}$.
The identity $c_2c_8=2c_7^2-c_8^2$ then gives a kernel vector. A change
of carrier frequency gives a general way of avoiding these coincidences.

\begin{prop}
Let $F\ge1$ and apply a rectangular pulse with constant detuning
$\Delta$ such that $\rho=(\Delta/\Omega)^2$ is irrational and
$\rho>F^2$. The full curve of quadratic readings determines every pair
weight for this spin.
\end{prop}
\begin{proof}
The square of the matrix $2H_i/\hbar$ is $(\Delta^2+\Omega^2D_i)I$.
Thus the retention probability is
\[
 w_i(s)=1-\frac{D_i}{2(D_i+\rho)}
              (1-\cos(s\sqrt{D_i+\rho})).
\]
Again $w_F=1$ and the change to cosines and a constant is invertible.
The nonconstant frequencies lie between $\sqrt\rho$ and $\sqrt{2\rho}$.
Their positive differences, the frequencies themselves and their sums
lie in disjoint intervals.

For $a,b$ chosen from the positive $D_i$, put
$u=(\sqrt{a+\rho}+\sqrt{b+\rho})^2$. Then
\[
 u^2-2(a+b+2\rho)u+(a-b)^2=0.
\]
If another pair gives the same $u$ with a different value of $a+b$,
subtraction forces $u$ to be rational, and then $\rho$ to be rational
since $u>0$. With the same $a+b$ we get the same $(a-b)^2$, hence the
same unordered pair. Thus each sum picks out its product as before.
\end{proof}

The detuned result concerns exact data over an unrestricted interval.
Large detuning reduces the contrast, particularly close to the stretched
class. The resonant design for holmium has the advantage that all
moving coordinates have full contrast.

\section{Length and number of pulses}

The last pulse of the uniform design in Section 7 has area $383/8$.
If coherence is lost before that pulse ends, can we recover the same
stability by redistributing the readings over a shorter interval? We
allow arbitrary weights on the pulse areas. The quantity to minimize is
the duration of the longest pulse, at fixed $\Omega$.

Put $w_i(s)=(1+\cos(s\sqrt{121-i^2}))/2$ and let $f(s)$ be the real
column with entries $w_i(s)w_j(s)$ in lexicographic order, $0\le i\le
j\le11$. Thus $Q_W(w(s))=f(s)^tW$ when $W$ is written as a column of
78 entries. The coordinate corresponding to $(11,11)$ is identically one.

\begin{defn}
A design on $[0,S]$ is a probability measure $\nu$ on this interval.
Its inverse norm is the least $K$ such that
\[
 \|W\|_2\le K\left(\int_0^S |f(s)^tW|^2\,d\nu(s)\right)^{1/2}
\]
for every real table $W$, with value $+\infty$ when no such $K$ exists.
We denote by $S_*$ the infimum of $S$ for which a design with inverse
norm at most $27$ exists.
\end{defn}

For a discrete design the integral is a weighted mean of squares.
Rational weights can be implemented in the mathematical model by
repeating settings with the corresponding frequencies. The bound on
the inverse norm is exactly the least squares error guarantee of
Section 7 with this data norm.

To absorb the target constant, put $a(s)=27f(s)$ and set
\[
 G(\nu)=\int a(s)a(s)^t\,d\nu(s).
\]
Our condition is $G(\nu)\succeq I_{78}$, where $\succeq$ denotes the
order on real symmetric matrices. For a fixed interval, maximizing the
smallest eigenvalue of $G$ is the classical $E$-optimal design problem,
see Pukelsheim \cite{Puk}. For Fourier regression on a partial circle,
Dette and Melas \cite{DM} study $E$-optimality, and Dette, Melas and
Pepelyshev \cite{DMP} study $D$-optimality as the arc length varies.
Here we have products of cosines with incommensurable frequencies, and
we prescribe an eigenvalue bound while varying the interval.

\begin{thm}
The infimum $S_*$ is attained. All designs attaining it are supported on
a common finite set, and each assigns strictly positive mass to $S_*$.
\end{thm}
\begin{proof}
The design of Section 7 gives $S_*\le383/8$. Take a sequence of
feasible designs with upper endpoints tending down to $S_*$, all in
a common compact interval. Pass to a weakly convergent subsequence.
The limit is supported on $[0,S_*]$ and is feasible by continuity of
the entries of $G$. In particular $S_*>0$, since one reading gives
a matrix of rank one.

Consider the compact convex set of all $G(\nu)$ on $[0,S_*]$. It is
disjoint from the open convex set of matrices strictly greater than
$I$. Indeed if $G(\nu)\succ I$, the change $s\mapsto(1-\varepsilon)s$
would preserve feasibility for small $\varepsilon>0$, contradicting
minimality. Separation gives a nonzero real symmetric $Z$ with
\[
 \sup_\nu {\rm Tr}(ZG(\nu))\le\inf_{Y\succ I}{\rm Tr}(ZY).
\]
Necessarily $Z\succeq0$, since otherwise the right side is unbounded
below. Normalize $\mathrm{Tr}(Z)=1$. Taking point masses we get
\[
 a(s)^tZa(s)\le1\qquad(0\le s\le S_*).
\]
For every feasible $\nu$ on this interval the integral of the left
side is at least one. Hence $\nu$ is supported on the equality set.

We claim that this set is finite. Otherwise analyticity gives
$a(s)^tZa(s)=1$ on the whole real line. Write $Z=VV^t$. By the density
argument of Section 7, the polynomial $\|V^ta\|^2$ in $w_0,\ldots,w_{10}$,
with $w_{11}=1$, is identically one on the cube, hence on $\mathbb R^{11}$.
Each component of $V^ta$ is then a bounded real polynomial, hence
constant. The 78 entries of $a$ are 27 times distinct monomials of
degrees 0, 1 and 2. Thus only the row of $V$ corresponding to $(11,11)$
can be nonzero. Its squared norm is $\mathrm{Tr}(Z)=1$, so the polynomial
would equal $27^2$, a contradiction.

Every feasible design on the shortest interval is therefore supported
on this finite equality set. If it gave zero mass to $S_*$, its largest
support point would be strictly smaller than $S_*$.
\end{proof}

The proof explains how to exclude an entire interval. Given a real
matrix $V$ with 78 rows, put
\[
 H_V(s)=\|V^t a(s)\|_2^2,\qquad T_V={\rm Tr}(V^tV).
\]
If $H_V(s)<T_V$ on $[0,L]$, every design there gives
\[
 {\rm Tr}(V^tG(\nu)V)=\int H_V(s)\,d\nu(s)<T_V,
\]
which contradicts $G(\nu)\succeq I$. A bound at finitely many test
points alone would leave open the possibility of a design concentrated
between these points.

\begin{thm}
The least endpoint for the resonant holmium design with inverse norm at
most $27$ satisfies
\[
 \boxed{\quad 37.123451432<S_*<37.123451433 .\quad}
\]
At the upper endpoint of this enclosure a design with $195$ distinct
areas has inverse norm strictly less than $27$.
\end{thm}
\begin{proof}
Denote the displayed lower and upper numbers by $L$ and $U$. The proof
uses 2 rational tables. In \texttt{design.csv} the columns are the pulse
areas and probabilities multiplied by $10^{14}$ and $10^{18}$,
respectively. The file \texttt{dual.csv} gives the entries of a real
$78$ by $7$ matrix $V$ multiplied by $10^{18}$, with rows in the pair
order above. The calculation in \texttt{verify.py} uses only integer and
rational operations. We give the details, including the passage from
finitely many calculations to the entire interval.

\smallskip
\noindent\textit{Trigonometric evaluation.}
For $d=121-i^2$ put $c(s)=\cos(s\sqrt d)$ and $v(s)=c'(s)$.
At $s/1024$ the angle has absolute value below one. Compute the Taylor
polynomials in the area variable for $c,v$ of degrees 40 and 39. All
coefficients are rational since each pair of square roots contributes
$d$. Round to mesh $2^{-150}$. Both errors are bounded by
$11/41!+2^{-151}<10^{-39}$. Double the argument 10 times using
\[
 (c,v)\longmapsto(2c^2-1,2cv)
\]
with the same rounding. On $|c|\le2$, $|v|\le12$ this map is
30-Lipschitz in the maximum norm. The true values satisfy $|c|\le1$,
$|v|\le11$. Hence the recursion $e\mapsto30e+2^{-151}$ keeps the
approximations in the box and gives final error below $\delta=10^{-23}$.

\smallskip
\noindent\textit{Upper bound.}
The 195 distinct areas lie in $[0,U]$ with largest area $U$, and the
probabilities are positive and sum to one. Round the computed entries of
$a$ at each node to mesh $2^{-60}$. Their errors are at most
$2^{-61}+54\delta<10^{-18}$. Form $\widetilde G$ with these rounded
columns and the exact probabilities. The integer matrix
\[
 10^{11}2^{120}10^{18}
     \left(\widetilde G-(1+10^{-11})I\right)
\]
has 78 positive leading principal minors, by the fraction-free
elimination described in Section 7. Since each entry of $a$ has absolute
value at most 27, the operator error is at most
$78\cdot55\cdot10^{-18}<10^{-11}$. Thus $G\succ I$. By continuity
the last pulse can be shortened slightly, giving $S_*<U$.

\smallskip
\noindent\textit{Lower bound.}
Write $H=H_V$ and $T=T_V$, with $1<T<2$ by integer addition.
Cover $[0,L]$ by 594 intervals of radius $1/32$, beginning at zero,
shifting the last interval to end at $L$. Expand $H$ at each center
through degree 22. Each term in $H$ involves 4 factors $w_i$. By
$|w_i^{(k)}|\le11^k$, the product rule and Cauchy--Schwarz,
\[
 \sum_\ell\left(\sum_j |V_{j\ell}|\right)^2\le78T,\qquad
 |H^{(k)}|\le 27^2\cdot78T\cdot44^k .
\]
Thus the Taylor remainder is at most
$120000(44/32)^{23}/23!<8\cdot10^{-15}$.

Compute derivatives at the centers using $c^{(k+2)}=-dc^{(k)}$.
Each $w_i^{(k)}$ has error at most $\delta\,11^k$. Expanding the
product of 4 perturbed factors gives the preceding derivative bound
times $(1+\delta)^4-1\le5\delta$ for the error. After summing the
Taylor terms the rounding error is at most
$120000\cdot5\delta e^{44/32}<10^{-15}$.

For the resulting polynomial $P$, we check positivity of
$T-10^{-10}-P$ throughout each interval. Map the interval to $0\le y\le1$,
so the displacement from its center is $(2y-1)/32$. The coefficient
of $\binom ni y^i(1-y)^{n-i}$ in the Bernstein expansion of $(2y-1)^k$
at degree $n=22$ is
\[
 \binom ni^{-1}\sum_j(-1)^{k-j}\binom kj\binom{n-k}{i-j}.
\]
Indeed expand $(y-(1-y))^k(y+(1-y))^{n-k}$ and collect powers of
$y$ and $1-y$. The basis functions are positive or zero and sum to one.

If all coefficients are strictly positive the interval passes. Otherwise
bisect it. Starting with the list of coefficients, repeatedly replace
neighboring entries by their averages, shortening the list by one.
The first entries of the successive lists give the coefficients for
the left half. The last entries in reverse order give those for the
right half, by the binomial formula. This is the de Casteljau subdivision
at the midpoint. The calculation terminates with 3056 intervals, all
passing, at depth at most 14. Consequently
\[
 H(s)\le P(s)+9\cdot10^{-15}<T\qquad(0\le s\le L).
\]
This excludes every design on $[0,L]$, proving $S_*>L$.
\end{proof}

The following picture gives the 195 probabilities at their respective
areas. The last pulse is indicated in orange. Its duration is about
$22.46\%$ shorter than the last pulse of the uniform grid.
\begin{center}
\begin{tikzpicture}[x=.332cm,y=.73cm,font=\small]
\foreach \p in {0,1,2,3}{
\draw[black!14] (0,\p)--(37.13,\p);
\node[left] at (0,\p) {\p\%};}
\foreach \x in {0,5,10,15,20,25,30,35}{\node[below] at (\x,0){\x};}
\draw[black!50] (0,0)--(37.13,0);
\node[below right] at (37.13,0) {$s$};
\draw[sea,line width=.9pt]
(0.000000,0)--(0.000000,0.870220)
(0.148122,0)--(0.148122,3.172232)
(0.297804,0)--(0.297804,0.238933)
(0.425338,0)--(0.425338,1.609561)
(0.586431,0)--(0.586431,0.482967)
(0.713864,0)--(0.713864,0.927997)
(0.885539,0)--(0.885539,0.431379)
(0.996888,0)--(0.996888,0.682217)
(1.166304,0)--(1.166304,0.011063)
(1.290581,0)--(1.290581,0.739861)
(1.456930,0)--(1.456930,0.047767)
(1.577138,0)--(1.577138,1.094403)
(1.742219,0)--(1.742219,0.240231)
(1.866493,0)--(1.866493,1.588227)
(2.027255,0)--(2.027255,0.179009)
(2.151371,0)--(2.151371,1.384705)
(2.576475,0)--(2.576475,0.315645)
(2.719867,0)--(2.719867,0.067180)
(2.890182,0)--(2.890182,0.207582)
(3.023993,0)--(3.023993,0.229414)
(3.305303,0)--(3.305303,0.949145)
(3.504092,0)--(3.504092,0.050635)
(3.597217,0)--(3.597217,0.173528)
(3.789248,0)--(3.789248,0.092305)
(3.866849,0)--(3.866849,0.373698)
(3.989956,0)--(3.989956,0.104620)
(4.165734,0)--(4.165734,0.469903)
(4.232628,0)--(4.232628,0.238989)
(4.439043,0)--(4.439043,0.570913)
(4.565809,0)--(4.565809,0.338345)
(4.738430,0)--(4.738430,0.761088)
(4.851776,0)--(4.851776,0.371497)
(4.988885,0)--(4.988885,0.594696)
(5.164696,0)--(5.164696,0.625765)
(5.274681,0)--(5.274681,1.002920)
(5.431320,0)--(5.431320,0.165538)
(5.557812,0)--(5.557812,0.815787)
(5.709541,0)--(5.709541,1.139902)
(5.866687,0)--(5.866687,0.886033)
(6.020087,0)--(6.020087,0.675770)
(6.117865,0)--(6.117865,0.639690)
(6.290708,0)--(6.290708,0.338648)
(6.330709,0)--(6.330709,0.148913)
(6.555468,0)--(6.555468,0.085367)
(6.834846,0)--(6.834846,0.294725)
(7.404068,0)--(7.404068,0.054750)
(7.567696,0)--(7.567696,0.117773)
(7.850694,0)--(7.850694,0.514936)
(7.986067,0)--(7.986067,0.079744)
(8.142668,0)--(8.142668,0.076267)
(8.435433,0)--(8.435433,0.277518)
(8.579976,0)--(8.579976,0.361554)
(8.728307,0)--(8.728307,0.655218)
(8.866236,0)--(8.866236,0.274640)
(9.174599,0)--(9.174599,0.182932)
(9.333829,0)--(9.333829,0.351978)
(9.613743,0)--(9.613743,0.512157)
(9.880560,0)--(9.880560,0.048758)
(10.005357,0)--(10.005357,0.159289)
(10.149707,0)--(10.149707,1.481637)
(10.312251,0)--(10.312251,0.122595)
(10.462783,0)--(10.462783,0.083068)
(10.604761,0)--(10.604761,0.473618)
(10.743102,0)--(10.743102,0.067566)
(10.891029,0)--(10.891029,0.402916)
(11.022797,0)--(11.022797,0.349053)
(11.155144,0)--(11.155144,0.229870)
(11.321559,0)--(11.321559,0.399889)
(11.829209,0)--(11.829209,0.403202)
(12.118668,0)--(12.118668,1.245656)
(12.415594,0)--(12.415594,0.312018)
(12.714243,0)--(12.714243,1.863618)
(12.866987,0)--(12.866987,0.024927)
(13.025007,0)--(13.025007,1.241427)
(13.313683,0)--(13.313683,0.048477)
(13.589677,0)--(13.589677,0.558040)
(13.748868,0)--(13.748868,0.294339)
(14.197572,0)--(14.197572,0.777605)
(14.504541,0)--(14.504541,1.131547)
(14.580617,0)--(14.580617,0.201517)
(14.790123,0)--(14.790123,0.704800)
(14.888163,0)--(14.888163,0.300828)
(15.042671,0)--(15.042671,0.305167)
(15.192390,0)--(15.192390,0.039112)
(15.330095,0)--(15.330095,0.653571)
(15.624353,0)--(15.624353,1.307545)
(15.921718,0)--(15.921718,0.939981)
(16.207609,0)--(16.207609,0.318248)
(16.343912,0)--(16.343912,0.238982)
(16.494589,0)--(16.494589,0.333349)
(16.643250,0)--(16.643250,0.227242)
(16.786483,0)--(16.786483,0.786095)
(16.932549,0)--(16.932549,1.002931)
(17.079597,0)--(17.079597,0.069647)
(17.372039,0)--(17.372039,0.108110)
(17.521465,0)--(17.521465,0.021760)
(17.657016,0)--(17.657016,0.807545)
(17.804535,0)--(17.804535,0.577258)
(17.939356,0)--(17.939356,0.428428)
(18.090276,0)--(18.090276,0.513375)
(18.236011,0)--(18.236011,1.254610)
(18.383850,0)--(18.383850,0.627999)
(18.530682,0)--(18.530682,0.228404)
(18.677251,0)--(18.677251,0.776945)
(18.821193,0)--(18.821193,0.138992)
(18.971634,0)--(18.971634,1.563179)
(19.112514,0)--(19.112514,0.088586)
(19.261175,0)--(19.261175,0.375629)
(19.531713,0)--(19.531713,0.310436)
(20.084863,0)--(20.084863,0.674503)
(20.367168,0)--(20.367168,0.219289)
(20.661064,0)--(20.661064,0.469037)
(20.813768,0)--(20.813768,0.012350)
(20.955076,0)--(20.955076,0.243119)
(21.240910,0)--(21.240910,0.107750)
(21.538075,0)--(21.538075,0.351087)
(21.684484,0)--(21.684484,0.156870)
(21.831377,0)--(21.831377,0.018117)
(21.986690,0)--(21.986690,0.022830)
(22.292734,0)--(22.292734,0.359996)
(23.185600,0)--(23.185600,0.053677)
(23.510548,0)--(23.510548,0.737489)
(23.633281,0)--(23.633281,0.675861)
(23.921999,0)--(23.921999,0.754599)
(24.094866,0)--(24.094866,0.194328)
(24.204354,0)--(24.204354,0.826032)
(24.369938,0)--(24.369938,0.052954)
(24.503124,0)--(24.503124,0.049580)
(24.798348,0)--(24.798348,0.000968)
(24.969731,0)--(24.969731,0.041647)
(25.103480,0)--(25.103480,0.341353)
(25.304043,0)--(25.304043,0.084924)
(25.381643,0)--(25.381643,0.209767)
(25.458021,0)--(25.458021,0.171215)
(25.696648,0)--(25.696648,0.262027)
(25.922577,0)--(25.922577,0.208318)
(26.222537,0)--(26.222537,0.025559)
(26.514534,0)--(26.514534,0.014996)
(26.648513,0)--(26.648513,0.102346)
(26.816487,0)--(26.816487,0.348859)
(26.933377,0)--(26.933377,1.031228)
(27.100791,0)--(27.100791,0.692494)
(27.226921,0)--(27.226921,0.382612)
(27.387721,0)--(27.387721,1.177763)
(27.516074,0)--(27.516074,1.273564)
(27.666225,0)--(27.666225,0.633873)
(27.779050,0)--(27.779050,0.161593)
(27.948582,0)--(27.948582,0.516685)
(28.235216,0)--(28.235216,0.333940)
(28.457688,0)--(28.457688,0.694506)
(29.225727,0)--(29.225727,0.492870)
(29.382021,0)--(29.382021,0.315516)
(30.016633,0)--(30.016633,0.074520)
(30.265286,0)--(30.265286,0.197923)
(30.280319,0)--(30.280319,0.232963)
(30.556728,0)--(30.556728,0.468564)
(30.819332,0)--(30.819332,0.515920)
(30.901942,0)--(30.901942,0.301653)
(31.073670,0)--(31.073670,0.894008)
(31.170131,0)--(31.170131,0.201789)
(31.357310,0)--(31.357310,0.581871)
(31.424499,0)--(31.424499,0.403255)
(31.634628,0)--(31.634628,0.309580)
(31.749692,0)--(31.749692,0.240949)
(31.940847,0)--(31.940847,0.457919)
(32.019625,0)--(32.019625,0.430188)
(32.220033,0)--(32.220033,0.166030)
(32.324967,0)--(32.324967,0.227519)
(32.519521,0)--(32.519521,0.048609)
(32.723829,0)--(32.723829,0.425895)
(33.045787,0)--(33.045787,0.511755)
(33.331915,0)--(33.331915,0.360453)
(33.591754,0)--(33.591754,1.094692)
(33.725430,0)--(33.725430,0.071098)
(33.893719,0)--(33.893719,0.039372)
(34.169325,0)--(34.169325,0.321562)
(34.447363,0)--(34.447363,0.413439)
(34.592182,0)--(34.592182,0.048845)
(34.737923,0)--(34.737923,0.591197)
(34.889095,0)--(34.889095,0.409232)
(35.167338,0)--(35.167338,0.166457)
(35.310414,0)--(35.310414,0.986113)
(35.454749,0)--(35.454749,0.610747)
(35.602577,0)--(35.602577,1.082597)
(35.737407,0)--(35.737407,0.263230)
(35.883682,0)--(35.883682,0.318336)
(36.025742,0)--(36.025742,2.944446)
(36.166798,0)--(36.166798,0.925724)
(36.318232,0)--(36.318232,1.587469)
(36.439882,0)--(36.439882,1.369713)
(36.592996,0)--(36.592996,0.869665)
(36.724142,0)--(36.724142,1.871162)
(36.868098,0)--(36.868098,1.018238)
(37.002954,0)--(37.002954,2.050247)
(37.123451,0)--(37.123451,1.539104)
;
\draw[rust,thick] (37.12345,0)--(37.12345,1.5391);
\end{tikzpicture}
\end{center}
Here is the obstruction for the shorter interval. We plot $H_V(s)/T_V$
near $L$, continuing the function a little beyond $L$ in orange.
The 7 test directions enter through their sum of squares. A feasible
design would have to make the average of this curve at least one.
\begin{center}
\begin{tikzpicture}[x=10.6cm,y=2.55cm,font=\small]
\foreach \y in {0,0.5,1}{
 \draw[black!17] (0,\y)--(1.2,\y);
 \node[left] at (0,\y) {$\y$};}
\foreach \x/\lab in {0/36,0.2/36.2,0.4/36.4,0.6/36.6,0.8/36.8,1/37,1.2/37.2}{
 \node[below] at (\x,0) {$\lab$};}
\draw[black!60,dashed] (0,1)--(1.2,1);
\draw[rust!70,densely dotted] (1.12345143,0)--(1.12345143,1.25);
\node[above,rust] at (1.12345143,1.25) {$L$};
\node[right] at (1.223,0) {$s$};
\draw[sea,thick] plot coordinates {
(0.0000000,0.7671624) (0.0025000,0.8063009) (0.0050000,0.8429055) (0.0075000,0.8765301)
(0.0100000,0.9067650) (0.0125000,0.9332421) (0.0150000,0.9556389) (0.0175000,0.9736828)
(0.0200000,0.9871544) (0.0225000,0.9958902) (0.0250000,0.9997844) (0.0275000,0.9987904)
(0.0300000,0.9929214) (0.0325000,0.9822501) (0.0350000,0.9669081) (0.0375000,0.9470839)
(0.0400000,0.9230210) (0.0425000,0.8950146) (0.0450000,0.8634084) (0.0475000,0.8285900)
(0.0500000,0.7909866) (0.0525000,0.7510594) (0.0550000,0.7092982) (0.0575000,0.6662153)
(0.0600000,0.6223396) (0.0625000,0.5782095) (0.0650000,0.5343669) (0.0675000,0.4913503)
(0.0700000,0.4496884) (0.0725000,0.4098932) (0.0750000,0.3724544) (0.0775000,0.3378327)
(0.0800000,0.3064548) (0.0825000,0.2787075) (0.0850000,0.2549336) (0.0875000,0.2354271)
(0.0900000,0.2204300) (0.0925000,0.2101290) (0.0950000,0.2046534) (0.0975000,0.2040731)
(0.1000000,0.2083984) (0.1025000,0.2175788) (0.1050000,0.2315045) (0.1075000,0.2500072)
(0.1100000,0.2728621) (0.1125000,0.2997906) (0.1150000,0.3304639) (0.1175000,0.3645063)
(0.1200000,0.4015006) (0.1225000,0.4409924) (0.1250000,0.4824957) (0.1275000,0.5254991)
(0.1300000,0.5694717) (0.1325000,0.6138695) (0.1350000,0.6581422) (0.1375000,0.7017395)
(0.1400000,0.7441182) (0.1425000,0.7847482) (0.1450000,0.8231195) (0.1475000,0.8587483)
(0.1500000,0.8911822) (0.1525000,0.9200067) (0.1550000,0.9448495) (0.1575000,0.9653852)
(0.1600000,0.9813395) (0.1625000,0.9924921) (0.1650000,0.9986799) (0.1675000,0.9997986)
(0.1700000,0.9958043) (0.1725000,0.9867137) (0.1750000,0.9726044) (0.1775000,0.9536136)
(0.1800000,0.9299368) (0.1825000,0.9018252) (0.1850000,0.8695830) (0.1875000,0.8335636)
(0.1900000,0.7941655) (0.1925000,0.7518275) (0.1950000,0.7070234) (0.1975000,0.6602566)
(0.2000000,0.6120541) (0.2025000,0.5629599) (0.2050000,0.5135288) (0.2075000,0.4643199)
(0.2100000,0.4158899) (0.2125000,0.3687863) (0.2150000,0.3235415) (0.2175000,0.2806660)
(0.2200000,0.2406424) (0.2225000,0.2039204) (0.2250000,0.1709109) (0.2275000,0.1419816)
(0.2300000,0.1174525) (0.2325000,0.0975927) (0.2350000,0.0826171) (0.2375000,0.0726839)
(0.2400000,0.0678935) (0.2425000,0.0682870) (0.2450000,0.0738461) (0.2475000,0.0844937)
(0.2500000,0.1000952) (0.2525000,0.1204602) (0.2550000,0.1453448) (0.2575000,0.1744555)
(0.2600000,0.2074523) (0.2625000,0.2439534) (0.2650000,0.2835400) (0.2675000,0.3257612)
(0.2700000,0.3701402) (0.2725000,0.4161799) (0.2750000,0.4633688) (0.2775000,0.5111878)
(0.2800000,0.5591160) (0.2825000,0.6066375) (0.2850000,0.6532473) (0.2875000,0.6984577)
(0.2900000,0.7418037) (0.2925000,0.7828487) (0.2950000,0.8211901) (0.2975000,0.8564630)
(0.3000000,0.8883453) (0.3025000,0.9165609) (0.3050000,0.9408827) (0.3075000,0.9611353)
(0.3100000,0.9771963) (0.3125000,0.9889977) (0.3150000,0.9965264) (0.3175000,0.9998233)
(0.3200000,0.9989828) (0.3225000,0.9941510) (0.3250000,0.9855232) (0.3275000,0.9733410)
(0.3300000,0.9578892) (0.3325000,0.9394908) (0.3350000,0.9185035) (0.3375000,0.8953138)
(0.3400000,0.8703325) (0.3425000,0.8439885) (0.3450000,0.8167232) (0.3475000,0.7889844)
(0.3500000,0.7612206) (0.3525000,0.7338745) (0.3550000,0.7073774) (0.3575000,0.6821434)
(0.3600000,0.6585638) (0.3625000,0.6370019) (0.3650000,0.6177882) (0.3675000,0.6012158)
(0.3700000,0.5875369) (0.3725000,0.5769593) (0.3750000,0.5696431) (0.3775000,0.5656996)
(0.3800000,0.5651888) (0.3825000,0.5681192) (0.3850000,0.5744474) (0.3875000,0.5840787)
(0.3900000,0.5968684) (0.3925000,0.6126237) (0.3950000,0.6311059) (0.3975000,0.6520341)
(0.4000000,0.6750884) (0.4025000,0.6999143) (0.4050000,0.7261275) (0.4075000,0.7533188)
(0.4100000,0.7810596) (0.4125000,0.8089076) (0.4150000,0.8364128) (0.4175000,0.8631235)
(0.4200000,0.8885923) (0.4225000,0.9123819) (0.4250000,0.9340719) (0.4275000,0.9532633)
(0.4300000,0.9695851) (0.4325000,0.9826989) (0.4350000,0.9923038) (0.4375000,0.9981405)
(0.4400000,0.9999954) (0.4425000,0.9977038) (0.4450000,0.9911521) (0.4475000,0.9802802)
(0.4500000,0.9650827) (0.4525000,0.9456093) (0.4550000,0.9219648) (0.4575000,0.8943086)
(0.4600000,0.8628525) (0.4625000,0.8278592) (0.4650000,0.7896392) (0.4675000,0.7485473)
(0.4700000,0.7049786) (0.4725000,0.6593639) (0.4750000,0.6121647) (0.4775000,0.5638680)
(0.4800000,0.5149798) (0.4825000,0.4660200) (0.4850000,0.4175152) (0.4875000,0.3699928)
(0.4900000,0.3239747) (0.4925000,0.2799704) (0.4950000,0.2384711) (0.4975000,0.1999436)
(0.5000000,0.1648242) (0.5025000,0.1335137) (0.5050000,0.1063719) (0.5075000,0.0837134)
(0.5100000,0.0658034) (0.5125000,0.0528542) (0.5150000,0.0450227) (0.5175000,0.0424080)
(0.5200000,0.0450501) (0.5225000,0.0529291) (0.5250000,0.0659655) (0.5275000,0.0840206)
(0.5300000,0.1068983) (0.5325000,0.1343472) (0.5350000,0.1660635) (0.5375000,0.2016944)
(0.5400000,0.2408426) (0.5425000,0.2830706) (0.5450000,0.3279060) (0.5475000,0.3748473)
(0.5500000,0.4233700) (0.5525000,0.4729324) (0.5550000,0.5229826) (0.5575000,0.5729650)
(0.5600000,0.6223269) (0.5625000,0.6705252) (0.5650000,0.7170333) (0.5675000,0.7613468)
(0.5700000,0.8029902) (0.5725000,0.8415224) (0.5750000,0.8765419) (0.5775000,0.9076918)
(0.5800000,0.9346642) (0.5825000,0.9572034) (0.5850000,0.9751095) (0.5875000,0.9882401)
(0.5900000,0.9965128) (0.5925000,0.9999049) (0.5950000,0.9984547) (0.5975000,0.9922600)
(0.6000000,0.9814771) (0.6025000,0.9663187) (0.6050000,0.9470509) (0.6075000,0.9239900)
(0.6100000,0.8974980) (0.6125000,0.8679781) (0.6150000,0.8358697) (0.6175000,0.8016424)
(0.6200000,0.7657901) (0.6225000,0.7288245) (0.6250000,0.6912690) (0.6275000,0.6536512)
(0.6300000,0.6164968) (0.6325000,0.5803226) (0.6350000,0.5456298) (0.6375000,0.5128974)
(0.6400000,0.4825766) (0.6425000,0.4550842) (0.6450000,0.4307978) (0.6475000,0.4100509)
(0.6500000,0.3931281) (0.6525000,0.3802619) (0.6550000,0.3716293) (0.6575000,0.3673499)
(0.6600000,0.3674837) (0.6625000,0.3720308) (0.6650000,0.3809311) (0.6675000,0.3940651)
(0.6700000,0.4112551) (0.6725000,0.4322677) (0.6750000,0.4568169) (0.6775000,0.4845671)
(0.6800000,0.5151382) (0.6825000,0.5481096) (0.6850000,0.5830262) (0.6875000,0.6194042)
(0.6900000,0.6567371) (0.6925000,0.6945021) (0.6950000,0.7321674) (0.6975000,0.7691988)
(0.7000000,0.8050666) (0.7025000,0.8392527) (0.7050000,0.8712571) (0.7075000,0.9006051)
(0.7100000,0.9268529) (0.7125000,0.9495939) (0.7150000,0.9684643) (0.7175000,0.9831477)
(0.7200000,0.9933796) (0.7225000,0.9989512) (0.7250000,0.9997121) (0.7275000,0.9955731)
(0.7300000,0.9865071) (0.7325000,0.9725504) (0.7350000,0.9538021) (0.7375000,0.9304234)
(0.7400000,0.9026361) (0.7425000,0.8707197) (0.7450000,0.8350087) (0.7475000,0.7958881)
(0.7500000,0.7537894) (0.7525000,0.7091848) (0.7550000,0.6625820) (0.7575000,0.6145175)
(0.7600000,0.5655502) (0.7625000,0.5162547) (0.7650000,0.4672136) (0.7675000,0.4190107)
(0.7700000,0.3722234) (0.7725000,0.3274153) (0.7750000,0.2851293) (0.7775000,0.2458807)
(0.7800000,0.2101502) (0.7825000,0.1783782) (0.7850000,0.1509586) (0.7875000,0.1282340)
(0.7900000,0.1104912) (0.7925000,0.0979569) (0.7950000,0.0907952) (0.7975000,0.0891049)
(0.8000000,0.0929180) (0.8025000,0.1021991) (0.8050000,0.1168457) (0.8075000,0.1366890)
(0.8100000,0.1614960) (0.8125000,0.1909719) (0.8150000,0.2247637) (0.8175000,0.2624646)
(0.8200000,0.3036187) (0.8225000,0.3477264) (0.8250000,0.3942510) (0.8275000,0.4426248)
(0.8300000,0.4922565) (0.8325000,0.5425383) (0.8350000,0.5928536) (0.8375000,0.6425850)
(0.8400000,0.6911212) (0.8425000,0.7378658) (0.8450000,0.7822441) (0.8475000,0.8237106)
(0.8500000,0.8617560) (0.8525000,0.8959137) (0.8550000,0.9257657) (0.8575000,0.9509482)
(0.8600000,0.9711561) (0.8625000,0.9861470) (0.8650000,0.9957447) (0.8675000,0.9998411)
(0.8700000,0.9983984) (0.8725000,0.9914488) (0.8750000,0.9790953) (0.8775000,0.9615095)
(0.8800000,0.9389303) (0.8825000,0.9116607) (0.8850000,0.8800641) (0.8875000,0.8445597)
(0.8900000,0.8056173) (0.8925000,0.7637515) (0.8950000,0.7195148) (0.8975000,0.6734911)
(0.9000000,0.6262878) (0.9025000,0.5785282) (0.9050000,0.5308436) (0.9075000,0.4838648)
(0.9100000,0.4382144) (0.9125000,0.3944981) (0.9150000,0.3532975) (0.9175000,0.3151618)
(0.9200000,0.2806009) (0.9225000,0.2500787) (0.9250000,0.2240066) (0.9275000,0.2027382)
(0.9300000,0.1865645) (0.9325000,0.1757095) (0.9350000,0.1703275) (0.9375000,0.1705005)
(0.9400000,0.1762369) (0.9425000,0.1874710) (0.9450000,0.2040639) (0.9475000,0.2258045)
(0.9500000,0.2524122) (0.9525000,0.2835402) (0.9550000,0.3187799) (0.9575000,0.3576657)
(0.9600000,0.3996811) (0.9625000,0.4442649) (0.9650000,0.4908188) (0.9675000,0.5387146)
(0.9700000,0.5873026) (0.9725000,0.6359200) (0.9750000,0.6838997) (0.9775000,0.7305786)
(0.9800000,0.7753068) (0.9825000,0.8174563) (0.9850000,0.8564292) (0.9875000,0.8916656)
(0.9900000,0.9226519) (0.9925000,0.9489273) (0.9950000,0.9700905) (0.9975000,0.9858054)
(1.0000000,0.9958060) (1.0025000,0.9999003) (1.0050000,0.9979739) (1.0075000,0.9899912)
(1.0100000,0.9759975) (1.0125000,0.9561182) (1.0150000,0.9305582) (1.0175000,0.8996000)
(1.0200000,0.8636001) (1.0225000,0.8229854) (1.0250000,0.7782479) (1.0275000,0.7299388)
(1.0300000,0.6786618) (1.0325000,0.6250658) (1.0350000,0.5698363) (1.0375000,0.5136870)
(1.0400000,0.4573509) (1.0425000,0.4015701) (1.0450000,0.3470870) (1.0475000,0.2946340)
(1.0500000,0.2449239) (1.0525000,0.1986403) (1.0550000,0.1564287) (1.0575000,0.1188873)
(1.0600000,0.0865588) (1.0625000,0.0599230) (1.0650000,0.0393896) (1.0675000,0.0252924)
(1.0700000,0.0178844) (1.0725000,0.0173333) (1.0750000,0.0237190) (1.0775000,0.0370315)
(1.0800000,0.0571704) (1.0825000,0.0839455) (1.0850000,0.1170783) (1.0875000,0.1562052)
(1.0900000,0.2008816) (1.0925000,0.2505870) (1.0950000,0.3047314) (1.0975000,0.3626628)
(1.1000000,0.4236751) (1.1025000,0.4870177) (1.1050000,0.5519047) (1.1075000,0.6175259)
(1.1100000,0.6830575) (1.1125000,0.7476731) (1.1150000,0.8105555) (1.1175000,0.8709082)
(1.1200000,0.9279666) (1.1225000,0.9810093) (1.1234514,1.0000000)
};
\draw[rust,thick] plot coordinates {
(1.1234514,1.0000000) (1.1250000,1.0293693) (1.1275000,1.0724435) (1.1300000,1.1097030)
(1.1325000,1.1407017) (1.1350000,1.1650841) (1.1375000,1.1825924) (1.1400000,1.1930719)
(1.1425000,1.1964757) (1.1450000,1.1928678) (1.1475000,1.1824249) (1.1500000,1.1654366)
(1.1525000,1.1423048) (1.1550000,1.1135406) (1.1575000,1.0797604) (1.1600000,1.0416810)
(1.1625000,1.0001121) (1.1650000,0.9559488) (1.1675000,0.9101615) (1.1700000,0.8637863)
(1.1725000,0.8179126) (1.1750000,0.7736711) (1.1775000,0.7322205) (1.1800000,0.6947333)
(1.1825000,0.6623820) (1.1850000,0.6363239) (1.1875000,0.6176865) (1.1900000,0.6075529)
(1.1925000,0.6069470) (1.1950000,0.6168195) (1.1975000,0.6380345) (1.2000000,0.6713563)
};
\end{tikzpicture}
\end{center}
The apparent contacts with the dashed line on the left of $L$ explain
why a drawing or even a fine sampling of this curve would be insufficient.
The strict inequality at each peak is established by the polynomial
bounds above.

For clarity, we describe how the 2 tables were found. At fixed $S$ we
allowed arbitrary positive measures, minimizing the total mass subject
to $G\succeq I$. A mass at most one suffices, since normalization can
only increase the information matrix in that case. Conversely every
feasible probability measure has mass one.

Starting on a mesh, we added maxima of the function $H_V$ to the list
of areas. To refine the numerical candidates we used the following
observation. If $H_V\le1$ and $G\succeq I$, then
\[
 T_V\le {\rm Tr}(V^tGV)=\int H_V\,d\nu\le\nu([0,S]).
\]
For equality, a discrete measure of masses $q_j>0$ at $s_j$ must satisfy
\[
 \left(\sum_j q_j a(s_j)a(s_j)^t-I\right)V=0,\qquad
 H_V(s_j)=1,\qquad H_V'(s_j)=0\quad(0<s_j<S),
\]
where the value condition holds at the endpoints as well. We refined
the nodes, masses and columns of $V$ jointly with these equations and
varied $S$ until the computed mass crossed one. The proof uses the
rounded tables on opposite sides of this crossing and is independent
of convergence of the search.

The number 195 counts distinct areas. The weights range from about
$9.68\times10^{-6}$ to $0.0317$. Implementing them by a limited number
of repetitions changes the data norm and requires a new check of the
smallest eigenvalue. Moreover, the ideal law for $w_i$ would need to
remain valid up to the longest pulse. The width $10^{-9}$ of the
enclosure refers to the mathematical design problem.

We now minimize the number of distinct areas. For $S\ge S_*$ let
$m(S)$ be the least support size of a design on $[0,S]$ with inverse
norm at most 27. It is finite by Theorem 8.2 and can only decrease
when $S$ increases. We use the abbreviations
\[
 U=37.123451433,\qquad P=37.123451454,\qquad Q=37.123451455 .
\]
These numbers are close enough for a change in the last decimal place
to matter.

\begin{thm}
The minimum number of areas satisfies
\[
 m(S)=195\quad (U\le S\le P),\qquad m(Q)=194.
\]
The least endpoint $S_{194}$ admitting a design with at most $194$
areas and inverse norm at most $27$ satisfies $P<S_{194}<Q$.
\end{thm}
\begin{proof}
Theorem 8.3 provides the 195 areas at $U$. For $Q$ we use the 194
areas of \texttt{fewer.csv}, with the same scaling as in
\texttt{design.csv}. The test of Theorem 8.3 with the same margin
$10^{-11}$ gives 78 positive pivots again. Thus both designs have
inverse norm strictly less than 27.

For the converse, Harman and Rosa \cite{HR} give conditions for
excluding points from the support of an $E$-optimal design. Here we
need to force the support of every feasible design to meet certain sets.
Suppose $X\subset[0,S]$ is a Borel set. If we find a matrix $V$ such
that
\[
 H_V(s)<T_V\qquad (s\in[0,S]-X),
\]
then every feasible design gives positive mass to $X$. Indeed, otherwise
integration contradicts $\mathrm{Tr}(V^tG V)\ge T_V$. We use different
matrices for different sets.

\smallskip
\noindent\textit{The separated areas.}
We take 193 disjoint closed intervals $C_j$ in $[0,Q]$, of length
at most $0.012$. For 192 of them the inequality holds off
$C_j$ on $[0,Q]$. For the interval centered near $24.79835$ we prove
it off $C_j$ on $[0,P]$. This accounts for at least 192 areas at $Q$
and 193 at $P$.

\smallskip
\noindent\textit{The close pair.}
There are 2 more areas to account for, near $30.2653$ and $30.2803$.
The interval
\[
 J=[30.245286150,30.300318974]
\]
is disjoint from all $C_j$. Divide $J$ into 46 consecutive closed
intervals $X_k$ with adjacent endpoints in common. For each $k$ a
matrix satisfies the strict inequality on
\[
 ([0,Q]-J)\cup X_k .
\]
If the support contained at most one point of $J$, we could choose
$X_k$ containing that point, or any $X_k$ if there were none. The
whole design would be supported on the displayed set, a contradiction.
This proves the required lower bounds of $192+2$ and $193+2$.

\smallskip
\noindent\textit{Verification.}
Each of the 239 rows of \texttt{areas.csv} starts with the endpoints
of 2 intervals to omit, in units of $10^{-9}$. A zero length interval
is ignored. The remaining 546 integers give the entries of $10^{15}V$
row by row. For a separated area we omit $C_j$, and in the exceptional
case also $[P,Q]$. For the close pair we omit the 2 pieces of $J$ on
either side of $X_k$. The program \texttt{areas.py} checks the
disjointness and covering assertions, including the positive lengths
of all $X_k$, and $0<T_V<2$ for each matrix.

We give the error estimates since the margins are small. Use 594
intervals of radius $1/32$ as in Theorem 8.3, now ending at $Q$, and
the same Taylor polynomials of degree 22 for $H_V$. The trigonometric
calculation now uses mesh $2^{-130}$. Starting with
$e_0=11/41!+2^{-131}$ and iterating $e_{j+1}=30e_j+2^{-131}$ gives
$e=e_{10}<2.3\cdot10^{-25}$. At a center $s_0$ form the Taylor
coefficients of $w_iw_j$ in $32(s-s_0)$ and round each to mesh $1/M$,
where $M=2^{90}$. Before this rounding the sum of their absolute values
is at most $(1+e)^2\exp(22/32)<2$. Rounding changes the coefficient
vector by at most $23/(2M)$ in the sum norm. Hence multiplying 2 such
polynomials and truncating gives an additional error at most $69/M$
in this norm.

With the derivative and Taylor estimates of Theorem 8.3 the total error
is bounded by
\[
 120000\left(\frac{(44/32)^{23}}{23!}+80e+\frac{69}{M}\right)
 <8\cdot10^{-15}.
\]
We test the difference between $T_V-10^{-13}$ and the computed
polynomial by Bernstein subdivision. A subinterval passes if all
coefficients are positive or if the whole subinterval lies in one
omitted interval. The computation finishes at maximum depth 30.
All endpoints are tracked exactly in units of $2^{-44}10^{-9}$.
The uniform margin gives the strict inequalities also at the boundary
points of the tested sets, by continuity. In particular it covers
$P$ for the exceptional row and both ends of each $X_k$.

Finally the set of endpoints admitting at most $k$ areas is closed.
For a convergent sequence of endpoints, pad the designs to $k$ points
with zero weights and pass to a subsequence on which all weights and
positions converge. The limiting information matrix still satisfies
the inequality. Thus $S_{194}$ exists and exceeds $P$. The strict
margin at $Q$ allows a small contraction, proving $S_{194}<Q$.
Monotonicity finishes the proof.
\end{proof}

The 194 areas were found by deleting the lightest point of the earlier
design, then solving the stationarity equations again at the new
endpoint. Deleting the point without readjusting the others need not
work. To construct the exclusion matrices we perturbed the 7 columns
of the dual solution, allowing the bound to fail in the omitted
intervals. Near a maximum we used the linearization
\[
 D(T_V-H_V(s))[W]=2\,{\rm Tr}\big(W^t(I-a(s)a(s)^t)V\big)
\]
to adjust the gaps at several peaks at once. These numerical choices
play no role in the verification of the tables.

The closedness argument shows that $m$ is a right-continuous step
function. At the left endpoint we know $m(S_*)\ge195$. We have not
established equality or uniqueness there. At the other end the rank
bound becomes exact.

\begin{thm}
For every sufficiently large $S$ we have $m(S)=78$. In fact $78$
distinct areas with equal weights suffice for inverse norm less than
$24$ on such an interval.
\end{thm}
\begin{proof}
At least 78 areas are necessary by rank. Let us temporarily prescribe
the 11 moving coordinates of $w$ freely in the cube. Append the last
coordinate $w_{11}=1$ to every distinct permutation in the following
table.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
First 11 coordinates & Number of points\\
\midrule
$(0,\ldots,0)$ & 1\\
$(0,1,\ldots,1)$ & 11\\
$(1,1/2,\ldots,1/2)$ & 11\\
$(0,0,2/3,\ldots,2/3)$ & 55\\
\bottomrule
\end{tabular}
\end{center}
Let $D$ have the 78 rows $(36w_iw_j)_{i\le j}$ so obtained. The
entries are integers. The matrix
\[
 24^2D^tD-78\cdot36^2 I
\]
has 78 positive leading principal minors by the same integer elimination,
implemented in \texttt{verify.py}. Thus the desired bound is strict on
the cube. By the density in Section 7 each point can be approximated
arbitrarily closely by a resonant pulse. Choose disjoint neighborhoods
small enough that positive definiteness persists. One visit to each
neighborhood gives 78 distinct areas, and their maximum is finite.
\end{proof}

This argument gives no practical upper bound on the waiting time.
We know some values near $U$ and the eventual value, leaving
the following problem.

\begin{question}
How does $m(S)$ depend on $S$ for $S\ge S_*$? In particular, what is
the first endpoint at which $78$ areas suffice for inverse norm at most
$27$?
\end{question}

Two numerical comparisons help interpret the pulse bounds.
For $n$ independent unbiased readings of the quadratic form, each of
variance $\sigma^2$, suppose the fractions allocated to the settings
are exactly their design weights. With $M=\int ff^t\,d\nu$, the
covariance of the least squares estimate is $\sigma^2M^{-1}/n$.
The root mean square error per coefficient is therefore
\[
 \frac{\sigma}{\sqrt n}\left(\frac{{\rm Tr}(M^{-1})}{78}\right)^{1/2}.
\]
For the 195 areas at $U$ and the 384 uniform areas of Section 7,
the traces are about 17233 and 10360, respectively. Under these
assumptions the shorter design has about 1.29 times the error per
coefficient. The inverse norm controls the worst direction.

Also, at $\Omega/(2\pi)=1$ MHz the pulse of area $U$ lasts about
$5.91\,\mu{\rm s}$. A relative error $\varepsilon$ in $\Omega$ can
change the largest phase by $11U|\varepsilon|\simeq408|\varepsilon|$.
For the bias field of Section 4, consider just the first order Zeeman
detuning with the carrier fixed at $m=0$. In the rectangular pulse
formula of Proposition 7.4 use $\rho_i=(0.006086\,i)^2$ for $i<11$
and leave $w_{11}=1$. With the same settings and weights as before,
the numerical inverse norms at $0.1$ G become $27.09$ for the 195
areas and $26.03$ for the 340 equally spaced areas. Even a small
detuning can therefore cost the guarantee of 27. These numbers
illustrate the idealized model and require experimental calibration.

\section{Phase measurements}

There is another way squares can enter the problem. A tensor light shift
in a linearly polarized geometry can have a term proportional to $m^2$,
see Li, Wyart, Dulieu and Lepers \cite{Li} and Yip \cite{Yip}. Suppose
that an interference experiment can convert such a phase to a population
and that one output can be selected. We first consider the ideal law
\[
 y_i(\theta)=\frac{1+\cos(i^2\theta)}2,\qquad 0\le\theta\le\pi .
\]
This requires a reference arm and calibrated relative phase. A shift
of the energy levels by itself does not change the populations. In this
section it is class 0 which is kept with certainty.

\begin{thm}
The curve $Q_W(y(\theta))$ determines every pair weight exactly for the
integer spins $0\le F\le16$. For every $F\ge17$ it has a nonzero kernel.
\end{thm}
\begin{proof}
Put $c_i=\cos(i^2\theta)$. Since $c_0=y_0=1$, there is again an
invertible change of variables on the quadratic forms. We have
\[
 2c_i c_j=\cos((j^2-i^2)\theta)+\cos((j^2+i^2)\theta).
\]
Make a graph with one edge for each $i\le j$, joining the vertices
$j^2-i^2$ and $j^2+i^2$. A loop has 2 ends at its vertex. The columns
of the unsigned incidence matrix are precisely the cosine coefficients
in this formula. At a vertex of degree one the coefficient of the
unique incident edge must vanish in every dependence.

Here is the finite elimination for $F=16$. Start with all 153 edges.
In each round count each endpoint among all remaining ends. Delete
simultaneously every edge having an endpoint of count one. The counts
are given below and can be verified by listing the pairs $0\le i\le j\le16$
as in \texttt{checks.py}.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Round&1&2&3&4\\
\midrule
Deleted&105&21&8&2\\
Remaining&48&27&19&17\\
\bottomrule
\end{tabular}
\end{center}
All 17 loops, one at each square, survive by definition. Thus only loops
remain, and they are independent. Every smaller system is a subset.

For $F=17$ we have the identity
\[
 c_5^2+c_{11}c_{13}+c_{12}^2=c_0^2+c_1 c_7+c_1 c_{17}.
\]
Indeed both sides give the multiset $0,0,48,50,288,290$ of frequencies
after multiplication by 2. The same relation works for every larger spin.
\end{proof}

For $F=11$ the largest frequency is 242. The 243 midpoints
$\theta_k=(k+1/2)\pi/243$, $0\le k<243$, suffice. In fact the discrete
inner products of the columns on this grid agree with the continuous
ones for normalized Lebesgue measure on $[0,\pi]$. This follows by
summing the cosines of frequencies 1 through 484 on the grid, each
giving zero. The numerical inverse norm in the conventions of Section 7
is about $48.72$. The threshold 16 belongs specifically to the phase
$i^2\theta$. The resonant pulse of Section 7 has a different frequency
list.

All controls so far treat $m$ and $-m$ alike. Even exact knowledge of the
78 coefficients allows a transfer of weight between distinct pairs
which have the same unordered absolute values. We end with a way of
removing this symmetry using a linear phase in addition to the quadratic
one.

Write $m=-11,\ldots,11$ and give these signed labels their natural order.
We now have 23 one-body terms and 276 unordered pair terms. In the rest
of the section $A_m,W_{mn}$ refer to these finer classes. Use the raw
rate
\[
 R(x)=\sum_m A_m x_m+\sum_{m\le n}W_{mn}x_mx_n.
\]
Grouping the coefficients by absolute value recovers the earlier
table. For instance, for $i>0$ the total weight of the class pair
$(i,i)$ is
\[
  W_{-i,-i}+W_{-i,i}+W_{ii}.
\]
The mixed pair occurs only once. If $x_{-i}=x_i$, the three terms
all multiply the same monomial $x_i^2$, so only their sum can be
recovered.

We can take all the signed labels as representatives of the field
$\mathbb F_{23}$. The usual parabola in the plane over a finite field
of odd characteristic is a Sidon set, see Cilleruelo \cite{Cill}.
Thus its unordered sums are unique. Real cosines introduce both signs
of every frequency, and the linear terms can also contribute at the
same frequencies as the products. We need to resolve both issues.

\begin{thm}
For $0\le j,k<23$ use the retention probabilities
\[
 x_m(j,k)=\frac12\left(1+\cos\left(\frac{\pi}{4}
       +\frac{2\pi}{23}\big(jm+k(m^2+1)\big)\right)\right).
\]
The $529$ values of $R$ determine all $23$ one-body terms and all $276$
signed pair weights. Even the nonconstant Fourier coefficients of these
readings suffice.
\end{thm}
\begin{proof}
Work over $\mathbb F_{23}$ in the frequency indices only. Put
$v_m=(m,m^2+1)$ and write $\chi_v(j,k)=\exp(2\pi\mathrm i\langle
v,(j,k)\rangle/23)$. We have
\[
 x_m=\frac12+\frac14\left(e^{\mathrm i\pi/4}\chi_{v_m}
                         +e^{-\mathrm i\pi/4}\chi_{-v_m}\right).
\]
All $\pm v_m$ are distinct, since $-1$ is a nonsquare. The sums
$v_m+v_n$ determine the unordered pair, since $m+n$ and $m^2+n^2$
determine $mn$. The differences $v_m-v_n$ for $m\ne n$ determine the
ordered pair, since division of the second coordinate by the first
gives $m+n$.

Let $X_r$ be the weight of the pair with sum $r$, or zero if there
is none. For $r\ne0$ let $P_r$ be the weight of the pair with oriented
difference $r$, again zero if absent. Thus $P_r=P_{-r}$. Put
$B_m=(4A_m+2d_m(W))/\sqrt2$, counting a loop twice as before. Expanding
the products gives, for $r\ne0$,
\[
 16\widehat R(r)=P_r+\mathrm i(X_r-X_{-r})+
 \begin{cases}
 (1+\sigma\mathrm i)B_a & r=\sigma v_a,\quad \sigma=\pm1,\\
 0&\text{otherwise},
 \end{cases}
\]
where the Fourier coefficient is the average against $\overline{\chi_r}$.
The phase $\pi/4$ makes the sum contributions purely imaginary and the
difference contributions real.

Suppose all these coefficients vanish. Away from the single frequencies
$\pm v_a$ we have $P_r=0$ and $X_r=X_{-r}$. At $v_a$, subtracting the
2 real equations gives $P_{v_a}=X_{v_a}-X_{-v_a}$. In particular the
only possible nonzero off-diagonal weights are at the pairs
\[
 e_a=\left\{a+\frac1{2a},\frac1{2a}\right\},\qquad a\ne0,
\]
obtained by solving $v_m-v_n=v_a$. Call $a$ active if this weight is
nonzero. For every active $a$ some nonzero pair must have sum $\pm v_a$.

A diagonal sum $2v_m=\pm v_a$ requires $a^2=2$ or $-2$, respectively,
by substituting $2m=\pm a$. Only 2 is a square modulo 23. The other
possible source is an active $b$, whose pair $e_b$ has sum
\[
 s_b=\left(b+\frac1b,\ b^2+3+\frac1{2b^2}\right).
\]
It cannot equal $v_a$, by comparing the second coordinate with one plus
the square of the first. Equality to $-v_a$ requires
$4b^4+12b^2+3=0$. The 2 roots in $b^2$ are $4,16$, giving $a^2=12,8$
respectively. Thus every active label has square in $\{2,8,12\}$.
In particular no label of square $4,16$ is active. This excludes the
second source altogether, and only $a=\pm5$ remain possible.

Finally $s_{\pm5}=(\mp4,11)$ are away from the single frequencies.
The opposite sum would have to be $(\pm4,12)$. The only diagonal
candidate is $2v_{\pm2}=(\pm4,10)$, and the other possible active pair
has second coordinate 11. Thus $X_{s_a}=X_{-s_a}$ excludes both
remaining labels.

All off-diagonal weights now vanish. The real parts force all $B_a=0$,
and $X_r=X_{-r}$ everywhere off zero. Two diagonal sums cannot be
opposite, since no $v_m=-v_n$. Thus the diagonal vanishes too, and
finally so does $A$.
\end{proof}

The calculation in \texttt{signed.py} checks the rank directly. After
the indicated change to $B_m$, the real and imaginary parts have integer
coefficients. The 528 real rows from the nonconstant frequencies have
rank 299 over the rationals. For the original 529 readings the numerical
inverse norm is about $42.09$ for all coefficients, and $26.88$ for
the pair weights after orthogonal projection away from the linear
columns. These values concern errors in the raw initial rates.

Let us return to the much simpler experiment that could precede any
of these spin measurements. In the dipole trap of Yip \cite[Table 3.2]{Yip},
the 3 rows of fitted rates in Section 1 concern data taken at different
powers. Our proposed comparison keeps the power fixed.

\begin{question}
In the optical dipole trap of Yip \cite[Chapter 3]{Yip}, is the initial
fractional loss rate an increasing affine function of the retained
fraction, within the uncertainties of preparation and readout?
\end{question}

There is an experimental precedent for varying the population while
holding other conditions fixed. Gregory et al.\ \cite[Fig.~1]{Gregory}
measured the dependence of the initial loss rate on density in a gas
of RbCs molecules by varying their number at fixed temperature and trap
frequencies. Jorapur et al.\ \cite[Fig.~4]{Jor} compared the decay of
SrF samples at different initial densities, keeping temperature and
trap depth fixed. Here we need independent thinning of the same initial
ensemble. The resonant pulse of Section 7 would be unsuitable for
uniform thinning, since it leaves the stretched states untouched.

First interleave full and quarter clouds, with independent repetitions
at zero and at a common delay $t$. Monitor spin composition, temperature,
cloud widths and readout linearity. Let $\Delta$ be the observed value
of $d_t(1)-d_t(1/4)$. If both readings have absolute errors at most
$\eta$, Theorem 3.4 gives
\[
 B\ge\max\{0,\Delta-2\eta,4(-\Delta-2\eta)\}.
\]
Thus $|\Delta|>2\eta$ suffices for detection at any delay under the
fixed clock model. A null result at a long delay can be inconclusive
even with exact counts.

For an illustration, suppose the unthinned initial signal is one in
the units of the 2 W fit and that the same quadratic equation holds
with initial value $u$ after thinning. By Section 2 this would give
\[
 S(u,t)=\frac{e^{-8.42t}}{1+u(55.7/8.42)(1-e^{-8.42t})}
\]
with $t$ in seconds. The curves below are predictions under this
normalization. In the independent loss model giving exactly the same
full curve in Section 2, all 3 curves coincide.
\begin{center}
\begin{tikzpicture}[x=.169cm,y=3.45cm,font=\small]
\foreach \y in {0,.25,.5,.75,1}{
 \draw[black!14] (0,\y)--(60,\y);
 \node[left] at (0,\y) {$\y$};}
\foreach \x in {0,10,20,30,40,50,60}{\node[below] at (\x,0) {$\x$};}
\node[below right] at (62,0) {$t$ (ms)};
\node[above right] at (0,1) {$S(u,t)$};
\foreach \u/\colour/\name/\yy in {1/rust/1/.166,.5/black!68/{1/2}/.261,.25/sea/{1/4}/.364}{
 \draw[thick,\colour] plot[domain=0:60,samples=91,variable=\z]
  (\z,{exp(-.00842*\z)/(1+\u*55.7/8.42*(1-exp(-.00842*\z)))});
 \node[right,\colour] at (60.4,\yy) {$u=\name$};}
\draw[black!50,densely dotted] (20,0)--(20,.673);
\fill[rust] (20,.417) circle (1.9pt);
\fill[sea] (20,.673) circle (1.9pt);
\end{tikzpicture}
\end{center}
At 20 ms the full and quarter values would be $0.417$ and $0.673$.
Such a separation, if observed, would tolerate an absolute error
below $0.127$ on each normalized count. Neither the normalization used here nor
a uniform bound on the individual removal rates follows from the
fitted coefficients alone.

Next include the half cloud and take several short delays. For
$0<\Lambda t<4/7$ and simultaneous errors at most $\eta$ on the 3
values of $d_t$, Theorem 3.6 gives
\[
 B\ge R_t^{\rm obs}-20\eta,\qquad C_t^{\rm obs}\le6\eta.
\]
A violation of the second inequality calls for checking the preparation
and the dynamics. The shorter measurements can also be used to estimate
the initial slopes and test the affine law. The empirical question
remains open. Conversion to microscopic collision coefficients still
requires the calibration and spatial information of Section 1.

\medskip
\noindent\textit{Computations.} The program \texttt{finite\_time.py} checks
the coefficients and the example of Section 3. The programs \texttt{checks.py},
\texttt{pulse.py} and \texttt{signed.py} perform the finite calculations
in Sections 5--7 and 9. The bounds of Section 8 are verified by
\texttt{verify.py} and \texttt{areas.py} with the 4 tables supplied.
These checks use the Python standard library. The optional program
\texttt{comparisons.py} uses NumPy for the numerical illustrations.

\end{document}